\documentclass[11pt,reqno]{amsart}
\usepackage[T1]{fontenc}
\usepackage{lmodern,amsmath,amssymb,mathtools}
\usepackage[a4paper,hcentering,textwidth=154mm,textheight=248mm,headheight=14pt,headsep=13pt]{geometry}
\usepackage[expansion=false]{microtype}
\usepackage{booktabs,enumitem,xcolor,needspace}
\definecolor{ink}{HTML}{174D61}
\usepackage[colorlinks,allcolors=ink,pdfencoding=auto,bookmarksnumbered=true]{hyperref}
\usepackage{bookmark}
\makeatletter
\newcommand{\statementbookmark}[2][2]{\bookmark[level=#1,dest=\@currentHref]{#2}}
\makeatother
\hypersetup{pdftitle={Automatic semifreeness and Kähler realization of Hamiltonian circle actions on six-manifolds},pdfauthor={Ce Shen}}
\setlist{topsep=3pt,itemsep=2pt,leftmargin=*}
\allowdisplaybreaks[2]
\newtheorem{result}{Theorem}
\renewcommand{\theresult}{\Alph{result}}
\newtheorem{lem}{Lemma}[section]
\newtheorem{prop}[lem]{Proposition}
\newtheorem{cor}[lem]{Corollary}
\theoremstyle{remark}

\newcommand{\PP}{\mathbb P}
\newcommand{\Z}{\mathbb Z}
\newcommand{\Q}{\mathbb Q}
\newcommand{\R}{\mathbb R}
\newcommand{\C}{\mathbb C}
\newcommand{\OO}{\mathcal O}
\newcommand{\SO}{\mathrm{SO}}
\newcommand{\PD}{\operatorname{PD}}
\newcommand{\arx}[1]{\href{https://arxiv.org/abs/#1}{arXiv:#1}}
\title[Automatic semifreeness in dimension six]
{Automatic semifreeness and K\"ahler realization of\\ Hamiltonian circle actions on six-manifolds}
\author{Ce Shen}
\address{Beijing Institute of Mathematical Sciences and Applications (BIMSA)\\
  Huairou District, Beijing 101408, China}
\email{\href{mailto:shence@bimsa.cn}{shence@bimsa.cn}}
\date{December 27, 2026}
\begin{document}
\begin{abstract}
Every effective symplectic circle action on a closed connected
six-manifold with \(b_1=0,\ b_2\leq2,\ b_3>0\) is semifree.
Its fixed components are three surfaces or, up to reversal,
a point, a surface and a complex projective plane.

For the three-surface type, which includes every spin example,
we give a complete equivariant symplectic classification by
explicit quadric surface fibrations. In particular, the given
symplectic form is K\"ahler for an invariant complex structure
making the manifold projective.

For a holomorphic circle of this type on a complex threefold
admitting a taming symplectic form, we recover the threefold
and its action from a double cover of the projective line and
a line bundle on the cover. For any invariant K\"ahler form,
the circle extends symplectically to \(\mathrm{SO}(3)\) exactly
when the line bundle has degree zero. It extends holomorphically
exactly when the line bundle is trivial.

\end{abstract}
\maketitle

\section{Main results}
Hamiltonian circle actions on six-manifolds can have finite
stabilizers of arbitrarily large order even when \(b_2=1\). On \(\C\PP^3\)
the diagonal action of weights \((0,1,2,N)\) has a stabilizer of
order \(N\) at \([1:0:0:1]\) for every \(N\ge3\). We show that
positive \(b_3\) rules out all nontrivial finite stabilizers when
\(b_1=0\) and \(b_2\le2\).

Let \((M,\omega)\) be a closed connected symplectic six-manifold
with rational Betti numbers satisfying
\begin{equation}\label{hyp}
 b_1=0,\qquad b_2\leq 2,\qquad b_3=2g>0.
\end{equation}
We impose no conditions on the fundamental group, integral
torsion, cup products or Pontryagin classes. Since \(b_1=0\),
every symplectic circle is Hamiltonian. We fix a period-one
generator and require isomorphisms to intertwine it. An action
is \emph{semifree} if it is free off the fixed set. All forms
on an oriented manifold are understood to induce its orientation.

\begin{result}[Automatic semifreeness]\label{automatic}
\statementbookmark{Theorem \theresult. Automatic semifreeness}
Under \eqref{hyp}, every effective symplectic circle is semifree.
It forces \(b_2=2\), simple connectivity and torsion-free integral
cohomology. Up to reversal the fixed components in moment order are
\[
 \begin{array}{c|ccc}
  \text{I}& S^2 &\Sigma_g&S^2\\
  \text{II}&\mathrm{pt}&\Sigma_g&\C\PP^2 .
 \end{array}
\]
In type I the normal weights are \((1,1),(-1,1),(-1,-1)\)
and the extremal fiber classes agree in the middle reduction.
In type II one has \(g=(m-1)(m-2)/2\) for an integer \(m\ge3\),
and no nonzero rational degree-two class has square zero.
Type I occurs exactly when the sums of tangent weights have
common parity. In particular a spin manifold always gives type I.
\end{result}

\subsection*{Classification in type I}
Let \(A_-\) and \(A_+\) be the symplectic areas of the minimum
and maximum spheres. For a moment map \(\mu\) put
\[
 a=\frac{\mu_{\max}-\mu_{\min}}2,\qquad
 b=\frac{A_-+A_+}2,\qquad n=\frac{A_--A_+}{2a}.
\]
Here \(a\) is half the moment length and \(b\) is the mean area.
The two areas are \(b+na,b-na\). Reversing the circle changes
the sign of \(n\). Put \(\sigma=0\) if \(M\) is spin and
\(\sigma=1\) otherwise. Let \(d=g+1\) and let
\(\epsilon\in\{0,1\}\) be the parity of \(d+\sigma\).

\begin{result}[Classification and K\"ahler realization]\label{class}
\statementbookmark[3]{Theorem \theresult. Classification and Kähler realization}
Under \eqref{hyp}, every effective symplectic circle of type I
admits an invariant integrable complex structure \(J\) for which
\((M,J)\) is projective and the given form \(\omega\) is K\"ahler.

The tuple \((g,\sigma,a,b,n)\) classifies the symplectic manifolds
with their parametrized actions up to equivariant symplectomorphism.
The exact parameter range is
\begin{equation}\label{params}
 g\ge1,\qquad \sigma\in\{0,1\},\qquad
 a>0,\qquad b>|n|a,\qquad n\in\Z+\epsilon/2 .
\end{equation}
With the middle value set to zero the moment values are
\(-a,0,a\). Forgetting the circle leaves exactly \(g,\sigma,a,b\)
up to symplectomorphism. Forgetting also the form leaves exactly
\(g,\sigma\) up to oriented diffeomorphism.
\end{result}

\subsection*{Quadric models}
For each tuple in \eqref{params} we give a representative over
\(\PP^1\), using projective bundles of lines. Set
\begin{equation}\label{model}
\begin{split}
 E_n&=\OO(\epsilon/2-n)\oplus\OO\oplus
          \OO(\epsilon/2+n)\oplus\OO(\epsilon-d),\\
 Q_{g,n}&=\{uw=f_\epsilon v^2-h_{2d-\epsilon}r^2\}\subset\PP(E_n).
\end{split}
\end{equation}
The coordinates \(u,v,w,r\) follow the order of the summands
and have weights \((-1,0,1,0)\). The subscripts on the binary
forms are degrees. Their product has simple zeros and \(f_0=1\).
Let \(F\) be the base class and \(H_0\) the dual tautological
class. Take any invariant K\"ahler form of class \(aH+bF\), where
\[
                  H=H_0+\tfrac{\epsilon}{2}F,\qquad
                  Z=H+\tfrac{2-d}{2}F .
\]
Denote the resulting oriented manifold by \(N_{g,\sigma}\)
and write \(N_g=N_{g,0}\).

\begin{cor}[Canonical marking]\label{marking}
\statementbookmark[3]{Corollary \thelem. Canonical marking}
The classes \(Z,F\) on \(N_{g,\sigma}\) are independent of the
model and of its orientation-preserving identification with
\(N_{g,\sigma}\). The pair \(Z-\sigma F/2,F\) is an integral
basis in degree two, and
\begin{equation}\label{wall}
 F^2=0,\quad Z^2F=2,\quad Z^3=5-g,\quad p_1F=0,\quad p_1Z=-4(g+1).
\end{equation}
Every symplectic form admitting an effective symplectic circle
has \(c_1(N_{g,\sigma},\omega)=2Z\) and class \(aH+bF\) in this marking.
\end{cor}

Thus the existence of a nonzero rational degree-two class of
square zero distinguishes type I from type II.

\subsection*{Extensions and automorphisms}
We return to both types. A rotation group means an effective
\(\SO(3)\)-action. An extension must contain the given circle
as a maximal torus.

\begin{result}[Compact connected symmetries]\label{groups}
\statementbookmark[3]{Theorem \theresult. Compact connected symmetries}
For a nontrivial compact connected Lie group acting effectively
and symplectically under \eqref{hyp}, the only possibilities are
\(S^1\) and \(\SO(3)\). A given symplectic circle extends to a
symplectic \(\SO(3)\) precisely in type I with \(n=0\).
On \(N_{g,\sigma}\) a form admitting a symplectic circle
admits a symplectic \(\SO(3)\) if and only if \(\epsilon=0\).
For even \(g\) there is no effective smooth
\(\SO(3)\)-action on the spin manifold \(N_g\).
\end{result}

For a given holomorphic circle of type I, Theorem~\ref{holomorphic}
assumes only that the complex structure admits a taming form.
It recovers a double cover \(h:C\to\PP^1\) on the middle curve.
If \(R_h\) is its ramification divisor and \(N_C^+\) the positive
normal line, the line bundle governing extension is
\[
             \mathcal A=N_C^+\otimes\OO_C(-R_h)
                      \in\operatorname{Pic}^{2n}(C).
\]
At \(n=0\) every invariant K\"ahler form allows symplectic
extension, but only the origin of the Jacobian allows holomorphic
extension (Corollary~\ref{intrinsic}). Theorem~\ref{autthm} classifies the
threefolds after forgetting the circle and computes their
connected automorphism groups. Proposition~\ref{components}
gives the component groups.

\subsection*{Proof strategy}
\emph{From Betti numbers to stabilizers.}
Morse theory forces a fixed surface of positive genus but leaves
open the possibility of isolated extrema. In Sections~\ref{morse}--\ref{one}
we combine integral equivariant classes, localization and moment
order to restrict the remaining weights. The last two candidates
would produce a vanishing sphere with the wrong self-intersection
in a ruled reduction (Lemma~\ref{vanish}). Section~\ref{rulings}
excludes the last nonunit weights at fixed spheres and identifies
the two rulings.

\emph{From fixed data to a symplectic model.}
In Section~\ref{models} we must match the embedding of the
middle surface in the reduction. It is a bisection for every
\(g\), so the isotopy theorem of Siebert--Tian \cite{ST} applies.
We compare the resulting holomorphic bisections to obtain the
geometric data required by Kessler--Wardenski \cite{KW}.
Section~\ref{unmarked} varies the quadric fibration in a fixed
K\"ahler class to compare different \(n\) after forgetting the
circle. Section~\ref{rotations} treats rotation groups.

\emph{From the middle curve to the threefold.}
In Section~\ref{complex} the two extremal basins are holomorphic
normal bundles. Their spaces of directions agree away from the
middle curve. The two opposite weights there extend this
identification across the curve and recover a binary quadratic
form cutting it out. This gives the quadric equation before
projectivity is known. Section~\ref{aut} identifies the bundle
\(\mathcal A\) in the family of lines on the quadrics.

\subsection*{Relation to earlier work}
Hui Li classified the fixed data and the twist for semifree
six-dimensional actions with \(b_2<3\) and fixed components of
dimension at most two \cite[Theorem 1]{Li}, computed the
cohomology and Chern data \cite[Theorem 2 and Corollaries 1--2]{Li}
and constructed the types relevant here \cite[Theorem 2]{Li2}.
Our three surfaces give Li's untwisted type (6a), with extremal
genus zero and normal degree of either parity. In particular the occurrence
of these data, including the cases of even \(g\), and the
exclusion of the twisted type in this range already follow
from her work once semifreeness and the dimension bound hold.
Li also obtains diffeomorphism for fixed middle genus and fixed
even normal degree at the minimum in this case
\cite[Proposition 2]{Li}. Section~\ref{unmarked} compares
different normal degrees and keeps track of the symplectic form.
For the more general semifree problem with only fixed surfaces
see Cho--Hwang--Suh \cite[Theorem 1.3]{CHS}.

Kessler--Wardenski \cite{KW} show that the general fixed-data
criterion of Gonzales \cite[Theorem 1.6]{Go} requires extra
hypotheses. We use their theorem for one interior level.
See \cite{KW2} for a different criterion
using equivariant cohomology, whose symplectic version assumes
simply connected fixed components and so excludes our middle
surface. The positive monotone case studied by Cho \cite{Cho} is disjoint
from type I, as we check in Section~\ref{rotations}.

The question about rotations is motivated by the smooth example
in \cite{Shen}. For holomorphic slices and reduction in the tame setting see
Tolman--Watts \cite{TW}. Ren--Tang \cite[Corollary 1.3]{RT}
give a general K\"ahler criterion covering Hermitian-symplectic
threefolds. Our argument reconstructs the given complex action
directly and does not use that criterion. In the terminology
of \cite[\S7]{ORSW}, the resulting projective actions are
equalized of bandwidth two for a suitable polarization. Here
the Picard number is two, outside the rank-one hypothesis of
\cite[Corollary 7.5]{ORSW}.

The relation of quadric surface fibrations to discriminant
double covers and bundles on them is classical. For the scheme of
lines see Hassett--Tschinkel \cite[\S3]{HT} and Xie
\cite[Lemma 3.2]{Xie}. Auel--Parimala--Suresh
\cite[Theorems 1 and 2.1]{APS} give the Clifford algebra correspondence
and the associated group scheme isomorphism for simple degeneration.
For the binary quadratic divisor and its line bundle see
Erman--Wood \cite[\S2, Proposition 2.3]{EW}. Here we recover the
binary divisor from an initially analytic circle action, then
identify the two summands of the ruled surface of lines with the
circle marking retained.

The triangular and \(\mathrm{PGL}_2\) alternatives on the generic
fiber appear in \cite[proof of Theorem D]{BFT} and
\cite[Lemma 3.4]{FZ}. The \(n=0\) model in \eqref{model} is an
Umemura fibration with known connected automorphism group
\cite[Corollary 4.4.7]{BFT}, \cite[Proposition 3.8]{FlZ}.
For automorphisms of ruled surfaces over their base, including
the decomposable and two-torsion cases, see Maruyama \cite{Mar}.
In Theorem~\ref{autthm} we identify the global translation space
with \(H^0(C,\mathcal A)\). In passing to the component group we
must also account for lifts of projectivities of the base.

\section{The possible fixed sets}\label{morse}
Throughout Sections~\ref{morse}--\ref{rulings} we assume
\eqref{hyp} and an effective symplectic circle. We start by
reducing Theorem~\ref{automatic} to three cases.

\begin{prop}[Fixed set alternatives]\label{alternatives}
\statementbookmark{Proposition \thelem. Fixed set alternatives}
There is exactly one interior fixed surface \(C\). It has genus
\(g\) and normal weights \((-1,1)\). The manifold is simply
connected and its integral cohomology is torsion-free.

A four-dimensional extremum gives type II with all the conclusions
of Theorem~\ref{automatic}. Otherwise, up to reversal, the only
possibilities left by the Morse count are
\[
\begin{array}{ccl}
 \text{minimum}&\text{maximum}&\text{isolated interior points}\\ \hline
 \mathrm{pt}&\mathrm{pt}&\text{none, or one each of indices two and four}\\
 \mathrm{pt}&S^2&\text{one of index two}\\
 S^2&S^2&\text{none}.
\end{array}
\]
\end{prop}

\noindent
Sections~\ref{two} and \ref{one} exclude the first two rows.
Section~\ref{rulings} treats the last row.

\subsubsection*{Conventions and localization}
We use \(S^1=\R/\Z\), with \(t\) acting on a line of weight
\(j\) by \(\exp(2\pi ijt)\). The moment convention is
\(d\mu=-\iota_{\mathcal X}\omega\) for the period-one field
\(\mathcal X\). We use \(u=c_1^{S^1}(\C_1)\). The weights of an equivariant class of degree two will mean its coefficients
of \(u\) on the fixed components. The
equivariant symplectic class has weights \(-\mu\), up to a
common constant, \emph{decreasing} from minimum to maximum.
Write \(c_1\) for the first Chern class of an invariant compatible
structure and use the canonical equivariant Chern classes.
The integral Borel spectral sequence gives
\[
  0\longrightarrow\Z u\longrightarrow H^2_{S^1}(M;\Z)
   \longrightarrow H^2(M;\Z)\longrightarrow0.
\]
Indeed \(H^1(M;\Z)=0\), and \(H^3(BS^1;\Z)=0\), killing the
two possible targets out of bidegree \((0,2)\). If \(M\) is spin,
\(c_1\bmod2=0\), so the coefficient sequence yields an
integral half of \(c_1\), even before torsion is excluded.
The equivariant first Chern class differs from twice a lift of
this half by a multiple of \(u\). Thus in the spin case all
fixed components have weight sums of the same parity.

In applications of localization \cite{AB,BV} we take rational
or real coefficients and put \(u=1\) after inverting \(u\).
For a surface \(D\) write \(t_D\) for its positive generator
with \(\int_Dt_D=1\). A weight line of degree \(a\) and
weight \(j\) has Euler class \(ju+a t_D\). Thus a surface
contributes the coefficient of \(t_D\) in the numerator divided
by the normal Euler class, with \(t_D^2=0\). A point contributes
the numerator divided by the signed weight product at \(u=1\).
In particular the sum is zero for total degree less than six
when the ambient manifold is \(M\).

\subsubsection*{The Morse count}
We recall the Morse facts we will use \cite{AB,Kirwan}.
The minimum and maximum are connected. The moment map and its
negative are perfect Morse--Bott functions over \(\Q\). The
extrema have \(b_1=0\) and a four-dimensional fixed component
must be extremal. A local extremum is global by perfection in
degree zero applied in each direction. A four-dimensional
extremum also has \(b_3=0\) by duality. Thus all of \(b_3=2g\)
comes from interior
fixed surfaces of index two, whose genera sum to \(g\).
Let \(r\) be the number of these surfaces. If \(i_2,i_4\) are
the numbers of interior isolated points of the indicated indices,
perfection gives
\begin{equation}\label{morsecount}
 \begin{split}
  b_2&=b_2(M_{\min})+r+i_2+{\bf1}_{\dim M_{\max}=4},\\
  b_2&=b_2(M_{\max})+r+i_4+{\bf1}_{\dim M_{\min}=4}.
 \end{split}
\end{equation}
Every fixed surface at an extremum is a sphere.

\subsubsection*{Finite subgroups}
We use two consequences of the slice theorem throughout.
First, a component fixed by a finite cyclic subgroup is symplectic.
The residual circle action is Hamiltonian and its extrema are
fixed by the original circle. At a circle fixed point the directions
fixed by the subgroup of order \(d\) are exactly those with weights
divisible by \(d\), including zeros. Along a connected such component
the normal weights agree as multisets modulo \(d\) by continuity of
the finite-group representation. Second, a fixed surface of
positive genus with a normal weight of absolute value \(d>1\)
forces another fixed surface of the same genus. Indeed the component
fixed by that subgroup is four-dimensional by effectiveness.
Here and below, weights normal to a fixed component are
relatively prime, since the derivative of an isometry at a fixed
point detects the kernel (use an invariant metric).
The given surface is extremal there. Applying perfection in both
directions shows that the other extremum has the same positive
first Betti number.

In particular if \(r=1\) the unique interior surface has weights
\((-1,1)\).

\subsubsection*{A four-dimensional extremum}
Suppose there is one and reverse the action if needed to make
it the maximum \(D\).
Equation~\eqref{morsecount} forces \(r=1,\ b_2=2\), a minimum
point, no other isolated points and \(b_2(D)=1\). The only
possible nonunit weights are at the minimum, since the normal
line to \(D\) has weight \(-1\). This is impossible. A moving
component fixed by a subgroup of order greater than one would
have two distinct extrema, both with a nonzero divisible weight.
Thus the action is semifree. Reductions near the minimum are
\(\C\PP^2\), by the scalar action, and near the maximum they
are diffeomorphic to \(D\). The only intervening wall, a surface
of weights \((-1,1)\), preserves the diffeomorphism type of the
reduction by the local calculation in Section~\ref{walllocal}.
Hence \(D\) is diffeomorphic to \(\C\PP^2\).
The point and the middle surface have weight sums three and
zero, so the parity observation excludes this case for spin
manifolds.

\subsubsection*{Integral classes}

In every case we can now use a point or sphere as minimum,
reversing if necessary. All other handles have index at least
two, also after a Morse perturbation along the critical manifolds.
Hence \(\pi_1(M)=1\). All fixed components have free integral
cohomology. The first page of the integral Morse--Bott filtration
is therefore free abelian, using the complex orientations of
the normal bundles. All differentials vanish by rational
perfection and induction over the pages, so integral cohomology
is free.

We use integral equivariant lifts with prescribed initial
restrictions. For an index-two critical component take its
equivariant negative Euler class on that component, zero on
all lower components and on the other components at the same
value. This extends to an integral class on \(M\). We do the
same from the top for a coindex-two component. Indeed at each
step of the equivariant Morse filtration the relative Thom class
restricts by multiplication by the equivariant Euler class. The
leading coefficient in \(u\) is a nonzero integer and all fixed
components have free cohomology. This multiplication is injective,
so the restriction to the preceding sublevel is onto.
It also follows by induction that restriction to the fixed
components of any sublevel is injective in equivariant cohomology.
One takes the direct sum of the Thom groups at simultaneous
critical components. A nonconstant list of weights guarantees
a nonzero ordinary class by the exact sequence above. We denote
the ordinary images of lifts by the same letters when the
cohomology group is clear.

\subsection{A calculation at a surface next to an isolated minimum}
Suppose the only fixed component strictly below an interior surface
\(C\) is an isolated minimum. Allow other components at its value.
Write \(P,S\) for the product and sum of the three positive weights
at the minimum. On \(C\) write the negative and positive equivariant
Euler classes as \(-l u+\alpha t\) and \(m u+\beta t\), with
\(l,m>0\) and \(\int_C t=1\).
Let \(y\) be the class from above, equal to \(m u+\beta t\)
on \(C\) and \(h u\) at the minimum. Then
\begin{equation}\label{neighbor}
 \alpha=\frac{l^2 h}{P},\qquad
 \beta=\frac{\alpha(h-m)}{l},\qquad
 2-2g_C=\frac{\alpha(S-h)}{l},\qquad
 \int_C\omega=\frac{lh}{P}(\mu_C-\mu_{\min}).
\end{equation}
Indeed at \(u=1\) the quotient \(y/e_C\) is \(1/(-l+\alpha t)\).
Localize \(y,y^2,yc_1,y\widehat\omega\) successively, choosing
the symplectic lift of weight zero on \(C\). All four integrals
vanish by degree. In particular \(h>0\), and \(h\geq S\geq3\)
if \(g_C>0\). For example the third sum gives
\(S\alpha/l=(2-2g_C)+\beta+m\alpha/l\), yielding the stated
Euler characteristic by the second identity.

This also completes the calculation for type II. Take \(l=m=P=1\)
and \(S=3\) in \eqref{neighbor}. Then \(h\ge3\),
\(\alpha=h,\ \beta=h(h-1)\), and \(2-2g=h(3-h)\).
Thus \(h\) is the integer denoted by \(m\) in
Theorem~\ref{automatic}.
The ordinary class \(y\) vanishes on \(D\) and localization gives
\[
             \int_M y^3=h^3-\alpha-2\beta=h(h-1)^2 .
\]
Since the symplectic class restricts nontrivially to \(D\),
the restriction kernel in rational degree two is exactly
\(\Q y\). A class of square zero must lie in this kernel by
the intersection form on \(D\), and hence must vanish.
From now on all fixed components have dimension at most two.

\subsection{Excluding two interior surfaces}
Suppose \(r=2\). By \eqref{morsecount} both extrema are points
and there are no other isolated points. Call the lower surface
\(C\) and the upper one \(D\), breaking ties arbitrarily. By reversing
the order and action if necessary assume \(g_C>0\).
Then \(l=1\) since there is no surface below \(C\).
If \(m>1\), the four-dimensional finite fixed component through
\(C\) must end at \(D\), which then has the same positive genus.
The negative weight there is \(-m\) since the kernel on this component
is determined at either extremum. The other weight is \(1\) by
the absence of higher surfaces. Normal representations give
\(-1\equiv 1\bmod m\), so \(m\leq2\). Consequently \(\beta>0\)
by \eqref{neighbor}.

Take \(y\) as above and let \(x\) be the class from below at \(D\).
Their ordinary parts form a real basis since \(x\) vanishes on
\(C\), \(y\) has positive degree there and \(x\) has distinct
weights at the minimum and \(D\). Write \([\omega]=R x+T y\).
Thus \(T>0\). The degree \(\beta'\) of \(x\) on \(D\) is nonzero
by its area. It is positive as well. Indeed apply \eqref{neighbor}
in the reverse direction. For \(g_D>0\) the argument just given
bounds the inward weight \(m'\) by two. For \(g_D=0\) and \(m'=1\)
we have \(h'\geq1\), so \(\beta'\geq0\). If \(g_D=0\) and \(m'>1\),
the four-dimensional finite fixed component cannot contain \(C\)
since extremal surfaces there have equal genus. Its other extremum
is the original minimum, an isolated point. Localizing \(1\) on
this component gives \(-\beta'/(m')^2\) plus the positive reciprocal
of the weight product at that point, proving positivity.

Now \(R>0\). Normalize the lift to \(Rx+Ty\). Its weights on
\(C,D\) are \(Tm>0,-Rm'<0\). In particular the levels cannot
coincide, and level zero is regular and nonempty.
The class \(x\) vanishes equivariantly on the entire sublevel up to
zero, by injectivity of fixed restriction in the Morse filtration.
Likewise \(y\) vanishes on the superlevel. The lift therefore vanishes
on the zero level. Its image in the real cohomology of the reduced
orbifold is the reduced symplectic class, whose square has positive
integral. Indeed on that level the equivariant representative
has zero moment term and the ordinary restriction is basic.
This contradiction proves \(r=1\). Substitution in
\eqref{morsecount} gives the three rows of
Proposition~\ref{alternatives}, completing its proof.

\section{Two isolated extrema}\label{two}
\begin{prop}\label{nopair}
\statementbookmark{Proposition \thelem. Excluding two isolated extrema}
The minimum and maximum cannot both be isolated.
\end{prop}

We fix notation for the remainder of the proof of
Theorem~\ref{automatic}. On the middle surface \(C\) let
\(\alpha,\beta\) be the degrees of the negative and positive
normal lines. Set \(t=t_C\) and \(c=\int_C c_1=2-2g+\alpha+\beta\).
Use \(x,y\) for the integral classes constructed at \(C\) from
below and above, respectively. Thus
\[
          x|_C=-u+\alpha t,\qquad y|_C=u+\beta t.
\]

\subsubsection*{Ordering the fixed components}
Suppose both extrema are points. By Proposition~\ref{alternatives}
there are either no interior points or two such points \(I,J\)
of indices two and four. Write \(P,-Q,Q',-P'\) for
the signed products at the minimum, \(I,J\) and the maximum, omitting
absent terms. Localizing \(1\) gives
\[
           \alpha-\beta=1/P-1/Q+1/Q'-1/P' .
\]
The positive and negative parts each have magnitude in \((0,2]\).
Thus \(|\alpha-\beta|\le1\) by integrality. If \(C\) is among
the first interior components, \eqref{neighbor} gives
\(\alpha=h/P>0,\ \beta=\alpha(h-1),\ h\ge S\ge3\), with \(S\)
the sum at the minimum. This forces \(\alpha=1,\ h=S=3\).
Then \(P=1\), contradicting \(\alpha=h/P\).

An index-four point \(J\) cannot be among the first interior
components either. Its degree-two class from above has support
only at \(J\) and the minimum. Localization of this class forces
nonzero weight at the minimum. Multiplication by the symplectic
lift of weight zero at \(J\) and localization then contradict
the distinct moment values. Reversing proves the analogous
assertions at the top. Thus \(b_2=2\) and the strict order is
\[
                   \min,\quad I,\quad C,\quad J,\quad \max .
\]

\subsubsection*{Equations at the two ends}
Let \(h,l\) be the weights of \(y\) at the minimum and \(I\).
Let \(-h',-l'\) be the weights of \(x\) at the maximum and \(J\).
Let \(S,T\) be the signed weight sums
at the minimum and \(I\), and \(S',T'\) the corresponding sums
at the maximum and \(J\) for the inverse circle. Put
\(K=\alpha+\beta\). Localizing \(y,y^2,yc_1\), and similarly
from the other end, gives
\begin{equation}\label{hl}
\begin{aligned}
  h/P-l/Q&=\alpha,& h^2/P-l^2/Q&=K,&hS/P-lT/Q&=c,\\
  h'/P'-l'/Q'&=\beta,& h'^2/P'-l'^2/Q'&=K,&h'S'/P'-l'T'/Q'&=c .
\end{aligned}
\end{equation}
For weights \((-a_0,b_0,c_0)\) at \(I\) with positive magnitudes,
\(T=b_0+c_0-a_0\le b_0c_0\le Q\), and similarly \(T'\le Q'\).
Thus localization of \(c_1\) yields
\begin{equation}\label{cineq}
       -2<c=S/P-T/Q+S'/P'-T'/Q'\le K .
\end{equation}
In particular \(P=1\) implies \(c>1\).

Whenever \(h\ne l\), the weights at the lower points show that
\(x,y\) are independent. Writing \([\omega]=r_1 x+s_1 y\),
moment order and the area of \(C\) give
\begin{equation}\label{momineq}
 \begin{split}
 &s_1(h-l)>0,\quad r_1(h'-l')>0,\quad \alpha r_1+\beta s_1>0,\\
 &s_1(l-1)+r_1>0,\qquad r_1(l'-1)+s_1>0 .
 \end{split}
\end{equation}

Since \(|\alpha-\beta|\le1\), it remains to treat equal degrees
(zero or nonzero) and degrees differing by one. Only the zero
case requires a further integral class.

\subsection{The zero degree case}
If \(\alpha=\beta=0\), the two ordinary classes vanish on \(C\) and thus
are proportional, since evaluation on \(C\) is nonzero by its
area. Both ordinary classes are nonzero by their weights.
Equivariantly \(y=\tau x+h u\), so
\(l=h,\ l'=h',\ 1=h-\tau,\ h=\tau h'\).
Hence \((h-1)(h'-1)=1\). The option \(h=h'=0\) contradicts
localization of \(y\widehat\omega\) since only \(C\) contributes
and its area is positive. Therefore \(h=h'=2\) and \(P=Q\).

Take the integral class \(v\) from below at \(I\).
It vanishes at the minimum and restricts to \(-a_0 u\) at \(I\).
Localizing \(vy\) gives, since at \(C\) one has
\(vy/e_C=-v\) at \(u=1\),
\[
                 \int_C v=2a_0/Q=2/(b_0c_0).
\]
Thus \(b_0c_0\leq2\). The weight sum \(T\) at \(I\) is at most
two, strictly below the sum \(S\) at the minimum. But localization
of \(yc_1\) gives \(2-2g=2(S-T)/P>0\), a contradiction.

\subsection{Equal nonzero degrees}
Suppose \(\alpha=\beta=t_0\ne0\). If \(h=l\), then
\eqref{hl} gives \(h=l=2\) and \(t_0=2(1/P-1/Q)\).
Integrality forces \((P,Q)=(1,2)\) or \((2,1)\). In the first, \(c=6-T\ge4>K=2\).
In the second, \(c=4-2=2>K=-2\).
Thus \(h\ne l\), and \eqref{momineq} applies.

Choose a coefficient with the sign of \(t_0\) and of largest
absolute value, say \(s_1\), interchanging the two equations
and their variables if necessary. Then \(h-l\) has the sign of
\(t_0\). Subtracting twice the first equality of \eqref{hl} from
the second gives
\[
                 \frac{h(h-2)}P=\frac{l(l-2)}Q .
\]
A negative common value forces \(h=l=1\). A zero value gives
\(\{h,l\}=\{0,2\}\), in which case \(l-1\) has sign opposite to
\(h-l\) and absolute value one. For a positive common value, if
\(h-1,l-1\) have the same sign then
\(t_0\) is the common positive value times
\(1/(h-2)-1/(l-2)\), of sign opposite to \(h-l\).
Otherwise \(l-1\) has sign opposite to \(h-l\) and absolute value
at least two. In both surviving cases \(s_1(l-1)\le-|s_1|\le-|r_1|\),
contradicting \(s_1(l-1)+r_1>0\).
\subsection{Unequal degrees}
After reversal let \(\alpha-\beta=1\). Thus
\[
    (1/P-1/Q)+(1/Q'-1/P')=1 .
\]
Both summands are strictly below one, hence positive. Moreover
\(P=1\) or \(Q'=1\), since otherwise \(1/P+1/Q'\le1\).
By \eqref{cineq}, \(K=2\beta+1\) is odd and at least \(-1\).

If \(K=\pm1\), then \(P\ne1\) by \eqref{cineq}, so \(Q'=1\),
\(T'=1\) and \(P'>1\). For \(K=1\) one has \(\beta=0\),
so \(h'=P'l'\) and \(1=(P'-1)l'^2\). Then \(P'=2,\ S'=4\)
and \(c=l'(S'-1)=\pm3\), impossible. For \(K=-1\) we have
\(\alpha=0,\ \beta=-1\), whence
\[
 h'=P'(l'-1),\qquad P'(l'-1)^2=l'^2-1 .
\]
If \(l'\ne1\), then \(P'=1+2/(l'-1)>1\), so \(l'>1\) and
\(c=(l'-1)S'-l'>-1\), a contradiction. If \(l'=1\), note that
\(h\ne l\) since \(\alpha=0\) and \(K\ne0\).
Now \eqref{momineq} requires both \(-s_1>0\) and \(s_1>0\).

It remains that \(K\ge3\), so \(\alpha\ge2,\ \beta\ge1\).
Equality \(h=l\) would give \(h=K/\alpha=2-1/\alpha\),
impossible. If \(s_1>0\), then \(h>l\). Having \(l\ge1\)
would give
\(K=h\alpha+l(h-l)/Q\ge2\alpha\), a contradiction.
Thus \(l\le0\) and \(r_1>s_1(1-l)\ge s_1\).
If \(s_1<0\), the area inequality gives \(r_1>0\).
In either case \(r_1>0,\ r_1>s_1\), so \eqref{momineq} forces
\(h'>l'\ge1\). But then
\[
   K=(h'+l')\beta+h'l'(1/Q'-1/P')>3\beta\ge2\beta+1=K .
\]
This proves Proposition~\ref{nopair}.

\section{One isolated extremum}\label{one}
\begin{prop}\label{onepoint}
\statementbookmark{Proposition \thelem. An isolated extremum forces type II}
If an extremum is isolated, the action has type II up to reversal.
\end{prop}

By Propositions~\ref{alternatives} and \ref{nopair} we need only
exclude the second row of the table. Take an isolated minimum
\(P_0\), an index-two point \(P_1\), the interior surface \(C\)
and a maximum sphere \(S\).
We allow either order of \(C,P_1\), including equality of values.
First we restrict the class \(y\) from above to the components
fixed by finite subgroups. This determines all weights except
the negative weight at \(P_1\) and its opposite at \(P_0\).
Localization then leaves two candidates, which we exclude in
the reduction just above \(P_1\).

\subsection{A restriction on the weight at the minimum}
Write \(P,S_0\) for the product and sum at \(P_0\). Let the
weights at \(P_1,S\), respectively, be
\[
 (-e,r_1,s_1),\qquad(-p,-q),\qquad
 Q=e r_1s_1,\quad S_1=-e+r_1+s_1 ,
\]
with positive magnitudes and \(\gcd(p,q)=1\).

Write \(h,l\) for the integer weights of \(y\) at \(P_0,P_1\).
Recall that \(y|_C=u+\beta t\), \(y|_S=0\) and \(l=0\) if
\(\mu_1\geq\mu_C\), where \(\mu_i=\mu(P_i)\).
Localization of \(y,y^2,yc_1,y\widehat\omega\), with the
symplectic lift of weight zero at \(C\), gives
\begin{equation}\label{oneY}
\begin{aligned}
 \alpha&=h/P-l/Q,&
 \alpha+\beta&=h^2/P-l^2/Q,\\
 c&=h S_0/P-l S_1/Q,&
 \int_C\omega&=\frac hP(\mu_C-\mu_0)-\frac lQ(\mu_C-\mu_1).
\end{aligned}
\end{equation}
Indeed \(y/e_C=1/(-1+\alpha t)\) at \(u=1\).
In particular \(h\ne0\). Otherwise the area forces \(l\ne0\),
so \(\mu_1<\mu_C\) and \(l<0\). Then \(\alpha=-l/Q\) is a
positive integer, whence \(-l\geq Q\geq e\). Subtraction gives
\[
                  2-2g=\alpha(S_1-l)\geq2\alpha>0 .
\]
This contradicts \(g>0\).

\subsection{Finite stabilizers}
For \(p>1\) let \(N_p\) be the component fixed by the subgroup
of order \(p\) through \(S\), and similarly for \(q>1\).
It has dimension four, maximum \(S\) and kernel of order \(p\),
read from the single normal weight to \(S\) within it.
It misses \(C\) and contains at least one of the two points.

Every nonunit weight direction at a point lies in such a component
or along a sphere joining \(P_0\) to \(P_1\). Indeed consider the
fixed component of the subgroup of order the weight magnitude.
In dimension two it misses \(S,C\), so must join the points with
opposite weights \(e,-e\). In dimension four its maximum must
be \(S\), since \(P_1\) has only one negative weight. Thus the
order divides \(p\) or \(q\), and inclusion and dimension identify
the component with \(N_p\) or \(N_q\). In particular a connecting
sphere of the first kind, if present, exhausts the negative
direction at \(P_1\).

Divide the weights on \(N_p\) by \(p\) to make the action
effective. The weight at the top is \(-1\). With just one point
the weights there are \((1,1)\). A larger weight would give a
finite fixed surface with no higher endpoint. With both points,
\(P_0\) is the minimum and \(P_1\) is a saddle, so \(p\mid e\).
The positive weight at \(P_1\) after division is again one.
Any weight larger than one at \(P_0\) must run to \(P_1\) and
equal \(e/p\). Conversely if \(e/p>1\), its negative direction
at \(P_1\) must run down to \(P_0\). Relative primeness therefore
gives the pair \((e/p,1)\) at \(P_0\).

\Needspace{4\baselineskip}
Suppose \(p>1\) or \(q>1\).
\begin{enumerate}[label=\textup{(\roman*)}]

\item A component contains just \(P_0\) besides \(S\).
Localize the restriction of \(y\) on this four-manifold using
the original circle. The integral vanishes by degree, and the
only possible term is \(h/p^2\) (or \(h/q^2\)). This contradicts
\(h\ne0\).
\item A component, say \(N_p\), contains both points.
Its tangent weights before division are \((e,p),(-e,p)\).
If \(q>1\), \(N_q\) must also contain both points, since a
single-point component would need two slots of weight \(q\)
at one point, whereas \(q\) is coprime to \(p\) and \(p\mid e\).
When \(q=1\) the remaining slots have weight one, since the
negative direction already lies in \(N_p\) and cannot belong to
a two-dimensional order-\(e\) component.
Thus \(P=Q=epq\) and \(S_0-S_1=2e\). Localization of \(y\)
on \(N_p\) gives \((h-l)/(ep)=0\). In \eqref{oneY} the area
is now \(h(\mu_1-\mu_0)/P\), so \(h>0\). But
\(\alpha=\beta=0\) and \(2-2g=c=2h/(pq)>0\).
\item All such components contain just \(P_1\) besides \(S\).
Only one is possible, say \(N_p\), since \(P_1\) has only two
positive directions. Hence \(q=1\). By the exhaustion above
the lists are \((e,1,1),(-e,p,p),(-p,-1)\). If \(e>1\), the
normal representations on the connecting sphere give
\(e\mid(p-1)\). On \(N_p\) the transverse weights \(-e,-1\)
give \(p\mid(e-1)\), contradicting \(0<e-1<p\).

If \(e=1\), localization of \(y\) on \(N_p\) gives \(l=0\).
By \eqref{oneY}, \(h>0,\ \alpha=h,\ \beta=h(h-1),\ c=3h\).
Thus \(2-2g=h(3-h)\), so \(h\ge3\). Let \(a_0,b_0\) be the
degrees at \(S\) in the \(-p,-1\) directions. Localizing \(1\)
on \(N_p\) gives \((1-a_0)/p^2=0\). With \(a_0=1\), localization
of \(1,c_1\) on \(M\) gives
\[
 \begin{aligned}
 0&=1-1/p^2+\beta-\alpha+1/p^2+b_0/p=(h-1)^2+b_0/p,\\
 0&=3-(2p-1)/p^2-c+2/p-1/p^2-b_0=3-3h-b_0 .
 \end{aligned}
\]
This implies \(p(h-1)=3\), impossible for \(p\ge2,\ h\ge3\).
\end{enumerate}
Hence \(p=q=1\). Any remaining nonunit weight must belong to
the single possible connecting sphere. The point weights are
therefore \((e,1,1),(-e,1,1)\), including the case \(e=1\).

\subsection{The two remaining candidates}

Write \(D=\int_S c_1(\nu_S)\). At \(u=1\) the inverse Euler
classes of \(C,S\) are \(-1-(\alpha-\beta)t\) and \(1+D t_S\),
respectively, with \(\int_S t_S=1\). Localization of \(1,c_1\)
gives \(D=\alpha-\beta\) and \(c=4-D\). Since \(P=Q=e\),
\eqref{oneY} becomes
\[
  \alpha=(h-l)/e,\qquad \alpha+\beta=\alpha(h+l),\qquad
  c=h+l+2\alpha .
\]
Eliminating \(D\) gives \((1-\alpha)(h+l-4)=0\). If \(\alpha=1\),
then \(2-2g=c-\alpha-\beta=2\), impossible. Therefore
\begin{equation}\label{unit}
 h+l=4,\qquad\alpha=g+1,\quad \beta=3\alpha,\quad
 D=-2\alpha,\qquad l=2-e\alpha/2\leq1 .
\end{equation}

We determine the order before using the support of \(y\).
The ordinary classes \(c_1,y\) are independent since \(y\ne0\)
vanishes on \(S\) while \(c_1\) has degree \(2-2\alpha<0\)
there. Write \([\omega]=R c_1+T y\). Then \(R<0\) by the area
of \(S\). The difference of the lift weights at \(P_0,P_1\)
gives \(2eR+e\alpha T>0\), so \(T>0\) and \(R>-\alpha T/2\).
The lift weight at \(C\) minus that at \(P_1\) is
\[
      (e-2)R+(1-l)T
       =(\alpha-1)T+(e-2)(R+\alpha T/2) .
\]
For \(e=1\) the left expression is positive since \(l\le1\)
and \(R<0\). For \(e\ge2\) the right expression is positive.
Thus \(\mu_C<\mu_1\), so \(l=0\). As \(e\alpha=4,\ \alpha\ge2\),
the remaining possibilities are
\begin{equation}\label{last}
 (e,\alpha,\beta,g,D)=(1,4,12,3,-8)\quad\text{or}\quad
                     (2,2,6,1,-4).
\end{equation}

\subsection{A vanishing sphere in the upper reduction}\label{vanishing}
The following local argument uses only the two highest critical
values.

\begin{lem}[Vanishing sphere]\label{vanish}
\statementbookmark[3]{Lemma \thelem. Vanishing sphere}
Let a Hamiltonian circle on a closed connected symplectic
six-manifold have maximum sphere \(S\) of weights \((-1,-1)\).
Suppose the next lower critical level, of value \(\lambda\),
contains an isolated point of weights \((-e,1,1)\), \(e>0\).
If \(D=\int_S c_1(\nu_S)\) and \(A=\int_S\omega\), then
\[
               e=2-D,\qquad \mu_{\max}-\lambda=A .
\]
\end{lem}
\begin{proof}
Write \(\Delta=\mu_{\max}-\lambda\). The levels between the
two values are free, since this holds just below \(S\) and
normalized invariant gradient flow identifies the regular
levels in this interval. Identify the reductions with
\(W=\PP(\nu_S)\). Let \(L\) be a fiber and \(B\) the rational
class with \(B^2=0,\ B\cdot L=1\).
Write \(f\) for the pullback of the positive generator on \(S\)
and \(\xi\) for the dual tautological class. The normal form and
Duistermaat--Heckman variation \cite{DH} give the reduced class
at distance \(\delta\) below the maximum as \(Af+\delta\xi\).
Indeed the scalar reduction has fiber area \(\delta\) and the
inward slope is the dual tautological class. By the projective
bundle relation \(\xi^2=-D,\ \xi(L)=1\), so \(\xi(B)=-D/2\).
The first Chern class of the reduction is \(2\xi+(2+D)f\),
by the vertical tangent sequence near the maximum and deformation
along the interval. It evaluates to two on both \(B,L\).

At level \(\lambda+\rho\) for small \(\rho>0\), the local equation
at the isolated point is
\[
                 \pi(-e|z_0|^2+|z_1|^2+|z_2|^2)=\rho .
\]
Setting \(z_0=0\) gives a Hopf sphere in the chart. Its reduction
is an embedded symplectic sphere of area \(\rho\). The invariant
normal vector \(z_0(z_1,z_2)^{\otimes e}\) identifies its normal
line with the \(e\)-th power of the tautological line. Thus its
square is \(-e\).

The spheres vary smoothly for small positive \(\rho\), so their
class \(iB+jL\) is constant in the regular identification.
Since \(\delta=\Delta-\rho\), the area identity is
\[
         \rho=iA+(j-iD/2)(\Delta-\rho).
\]
Comparing coefficients gives \(j-iD/2=-1\) and \(iA=\Delta\).
In particular \(i>0\), so \(2ij=-e<0\) gives \(j<0\).
Adjunction gives \((i-1)(j-1)=0\). Thus \(i=1\), whence
\(\Delta=A\) and \(-e=2j=D-2\).
\end{proof}

In \eqref{last} we have \(\lambda=\mu_1\) because \(\mu_C<\mu_1\).
The pairs \((e,D)=(1,-8),(2,-4)\) both violate \(e=2-D\).
This proves Proposition~\ref{onepoint}.

\section{The three surfaces and the two rulings}\label{rulings}
By Propositions~\ref{alternatives} and \ref{onepoint} only
the last row of the table remains. Thus the fixed set consists
of the two extremal spheres and \(C\), and \(b_2=2\).

\begin{prop}[Semifreeness for three surfaces]\label{threesemi}
\statementbookmark{Proposition \thelem. Semifreeness for three surfaces}
Under \eqref{hyp}, if all fixed components are surfaces, the
action is semifree.
\end{prop}
\begin{proof}

Suppose a weight at the minimum has magnitude \(p>1\).
The corresponding four-dimensional finite fixed component meets
both spheres and misses \(C\). The weight at the top within it
is \(-p\) by the kernel. The same reasoning at either end shows
that the absolute weights coincide as a pair \(p,q\).
The transverse weights satisfy \(q\equiv-q\bmod p\), so coprimality
gives \(p=2\), and similarly \(q=1\). These arguments also cover
a nonunit weight first found at the maximum.

Write \(a_0,b_0\) for the degrees in the \(2,1\) directions at the
minimum. At the maximum they are \(-a_0,b_1'\) in the \(-2,-1\)
directions, by localization of \(1\) on the involution component.
Localizing \(c_1\) on \(M\) gives \(c=2-b_0-b_1'\).
Write \(y|_{\min}=h u+\gamma t_{\min}\). Then \(h=2v\) for an
integer \(v\), since the restrictions at points of the involution
component agree in \(H^2(B(\Z/2);\Z)\) and \(y\) vanishes at the
maximum. Localizing \(y\) on that component gives
\(\gamma=ha_0/2\). If \(h=0\), only \(C\) contributes to the
localization of \(y\widehat\omega\), contradicting its positive area.
Now localization of \(y,y^2,yc_1\) on \(M\) gives
\[
 \alpha=-v b_0,\qquad \alpha+\beta=v^2(a_0-2b_0),\qquad
 c=v(2+a_0-2b_0).
\]
For example at the minimum the Euler class at \(u=1\) is
\((2+a_0t_{\min})(1+b_0t_{\min})\).
Reversal gives \(c=v'(2-a_0-2b_1')\) for a nonzero integer \(v'\).
If \(c=0\), then \(0=c\le\alpha+\beta=-2v^2\), impossible.
Otherwise addition after division gives \(1/v+1/v'=2\).
Thus \(v=v'=1\), forcing \(2-2g=c-\alpha-\beta=2\).

All normal weights now have magnitude one, so the action is
semifree by the finite fixed component argument of
Section~\ref{morse}.
\end{proof}

The three weight sums are \(2,0,-2\). Together with the parity
calculation in type II, this proves the parity criterion of
Theorem~\ref{automatic}. The remaining assertion concerns the
fiber classes.

\subsection{Reduced classes and the surface wall}\label{walllocal}
Write \(-2m_-\) and \(-2m_+\) for the sums
of the normal degrees at the minimum and maximum. Their parity is
\(\sigma\) at both ends. Indeed the restriction of \(w_2(M)\)
to either sphere evaluates to the corresponding parity. Conversely
if the degree at the minimum is even, \(c_1\) is even on \(M\).
To see this, use degree at the minimum and the difference of
lift weights between the minimum and \(C\) as integral coordinates
on \(H^2(M;\Z)\). Restriction in degree two to the minimum is
onto by the integral Morse filtration, and the class \(x\)
has degree zero and weight difference one. These coordinates
therefore give an isomorphism, and both are even for \(c_1\).
One can equally use the maximum.

On either side let \(L_\pm\) be the fiber of the projectivized
normal bundle and \(B_\pm\) the unique rational square-zero
class with \(B_\pm\cdot L_\pm=1\). An integral basis is
\(B_\pm-\sigma L_\pm/2,L_\pm\), by the projective bundle
relation. For the extremal areas \(A_\pm\) defined in the
introduction, the same local calculation as in
Lemma~\ref{vanish} gives, at distance \(\delta\) inward from each end,
\begin{equation}\label{areas}
    \omega_{\rm red}(B_\pm)=A_\pm+m_\pm\delta,\qquad
    \omega_{\rm red}(L_\pm)=\delta .
\end{equation}
These formulas continue up to the middle reduction \(W\).

We specify how the identifications across the wall are used.
Write \(\mu(C)=0\) and \(W=\mu^{-1}(0)/S^1\), and let
\(\overline C\subset W\) be the image of \(C\). For this surface
wall the reductions on both sides are diffeomorphic to \(W\).
The reduced cohomology classes are continuous, with
\begin{equation}\label{walljump}
       [\omega']_- - [\omega']_+
           = e_+-e_- =\PD_W[\overline C].
\end{equation}
Here \(e_\pm\) are Euler classes from the respective sides,
with the Hopf bundle of the positive scalar action having Euler
number \(-1\). See \cite{GS}, \cite[(2)]{Li} and
\cite[\S3, in particular Lemma 3.17 and Notation 3.19]{KW}.

For clarity, the local model explains the smooth structure and
the comparison of classes. Use Hermitian connections with angular
forms \(\theta_-,\theta_+\) of period one on the two normal lines
of \(C\). Put \(r_\pm=\pi|z_\pm|^2\), using unitary frames.
By the equivariant symplectic neighborhood theorem the form near
the zero section is
\[
             \omega_C+d(r_-\theta_-+r_+\theta_+),
             \qquad \mu=r_+-r_- ,
\]
where pullbacks are implicit. The quotient normal line is the
tensor product, with angle the sum of the angles. Give it radial
coordinate \(\sqrt{s/\pi}\) for \(s=\min(r_-,r_+)\).
For a level \(t\ne0\) the smaller coordinate times the phase of
the larger one is smooth in this quotient chart. At zero the
radial prescription specifies the smoothed chart. The forms are
\[
       \omega_C+d\big(s(\theta_-+\theta_+)\big)
                        + |t|\,d\theta_{\operatorname{sign}(t)}
\]
on the respective sides, with the last term omitted at zero.
This shows in particular that the critical form extends across
\(\overline C\), inducing \(\omega_C\) there. Off a smaller tube
one transports by a normalized invariant flow, chosen on a collar
to agree with these coordinates on each side separately. The
one-sided identifications give a continuous path of forms to the
critical form. They induce the usual Morse identifications in
cohomology, since changing the increasing radial identification
in the tube gives an isotopy. To check the sign, give the Euler line the relation
\((p,v)\sim(\lambda p,\lambda^{-1}v)\) for \(\lambda\in S^1\).
Off the zero section transport with both phases fixed. If their
sum is \(\varphi\), passing from the gauge \(z_->0\) below to
\(z_+>0\) above uses \(\lambda=\exp(-2\pi i\varphi)\).
Thus the lower frame maps to \(\exp(2\pi i\varphi)\) times
the upper frame. The identifying section of the homomorphism
line has winding \(+1\) around a positive transverse disk, giving
the divisor in \eqref{walljump}.

\begin{prop}[Agreement of the rulings]\label{samelines}
\statementbookmark[3]{Proposition \thelem. Agreement of the rulings}
On the middle reduction the two fiber classes satisfy
\(L_-=L_+\).
\end{prop}
\begin{proof}
The surface \(W\) has a rational hyperbolic basis \(B=B_-,L=L_-\).
Both areas stay positive since their product is the reduced
volume. The first Chern class evaluates to two on both. Indeed
this holds near the minimum by the vertical tangent sequence of
the ruled surface and persists by deformation. Write
\([\overline C]=iB+jL\). Adjunction gives \(g=(i-1)(j-1)\).

The primitive integral square-zero classes of positive area are
\(L\) and \((1+\sigma)B\). If \(\sigma=1\) the latter has Chern
number four, so cannot be \(L_+\). If \(\sigma=0\), the upper
basis is either \((B,L)\) or \((L,B)\). In the latter case the slope
jump gives \(i=1+m_+,\ j=1+m_-\). Thus \(g=m_+m_->0\).
The two integers cannot both be negative since the area of
\(\overline C\) is positive. If both are positive, put
\(U=\omega_0(B), V=\omega_0(L)\) at the wall. Then
\[
                U=A_-+m_-V>V,\qquad V=A_++m_+U>U ,
\]
again impossible.
\end{proof}

This completes the proof of Theorem~\ref{automatic}.

\subsection{Recovering the symplectic parameters}
Use \(B=B_\pm,\ L=L_\pm\). The slope jump \eqref{walljump}
now gives \([\overline C]=2B+(m_-+m_+)L\), so adjunction gives
\(m_-+m_+=g+1=d\). The distance from either end to the middle
is \(\omega_0(L)\), hence equals the half-length \(a\).
Taking the difference and the mean in \eqref{areas} gives
\[
         n=\tfrac12(m_+-m_-),\qquad b=\omega_0(B)-\tfrac d2 a .
\]
Since \(2n=d-2m_-\equiv d+\sigma\bmod 2\),
\(n\in\Z+\epsilon/2\). With the middle moment normalized to
zero the data are
\begin{equation}\label{fixeddata}
\begin{array}{c|ccc}
  & \min & C & \max \\ \hline
  \text{moment} &-a&0&a\\
  \text{area} &b+na&2b+2da&b-na\\
  \text{normal degree sum} &2n-d&4d&-2n-d .
\end{array}
\end{equation}
Indeed \(\overline C\) has class \(2B+dL\) and its normal bundle
is the tensor product of the two normal lines by the transverse
product coordinate. This gives its square \(4d\) and the middle
normal degree sum. The slopes \eqref{areas} determine the Euler
class from below. Positivity at both extrema gives \(b>|n|a\).

\section{The models and equivariant uniqueness}\label{models}
\subsection{Existence}
In \eqref{model} the equation has values in
\(\OO_{\PP(E_n)}(2)\otimes\OO_{\PP^1}(\epsilon)\). Its discriminant
has \(2d\) simple zeros. At each singular quadric the derivative in
the base direction is nonzero at the vertex, proving smoothness.
The total space is connected by properness over the connected
base with connected fibers.
The two sections given by \(u,w\) and the double cover in \(u=w=0\)
are all the fixed components. The cover branches precisely at the
\(2d\) zeros, giving genus \(g\). The normal weights are as in
Theorem~\ref{automatic}, by eliminating the complementary coordinate
at either section and using \(u,w\) along the double cover.

The largest summand degree of \(E_n\) is \(\epsilon/2+|n|\), so
\(H+|n|F\) is integral and globally generated. The induced map embeds
each fiber of the projective bundle, and together with the base
projection gives an embedding. As
\(aH+bF=a(H+|n|F)+(b-|n|a)F\), the class is K\"ahler.
Averaging gives invariance. On the sections \(H\) has degrees
\(n,-n\). On a smooth fiber the conic cut out by \(r=0\) has degree two for \(H\). Its effective
circle has tangent weight one in absolute value at both ends,
so the moment length is \(2a\). To see Hamiltonianity without
any assumption on \(b_1\), choose the generating metrics in the
projective embedding invariant and use the projective moment
maps with the two positive coefficients just displayed.
Any other invariant form in the same class differs by the
differential of an invariant one-form, so has a moment map
with the same fixed values up to translation. The Morse count gives
\(b_1=0,\ b_2=2,\ b_3=2g\), and adjunction gives
\[
                 c_1=2H_0+(2+\epsilon-d)F=2Z .
\]
Hence \(w_2=\sigma F\bmod2\), with \(F\) primitive by the sections. By Section~\ref{rulings} their
data are exactly \eqref{fixeddata}.

\subsection{The topology}
Here \(F\) has degree one on the minimum and the class \(H_0\)
has weight difference one from the minimum to the middle, with
the dual tautological lift. Degree on the minimum and this weight
difference define integral coordinates on ordinary \(H^2\).
Indeed all classes lift and changing a lift by a multiple of \(u\)
does not change the difference. The values on \(F,H_0\) have
determinant of absolute value one and the domain is free of rank
two. Thus both \(F,H_0\) and \(F,Z-\sigma F/2\) are integral bases.

Since \(\deg E_n=2\epsilon-d\), the projective bundle relation and
the Euler and normal sequences give
\[
 \begin{split}
 &F^2=0,\quad H_0^2 F=2,\quad H_0^3=-2\deg E_n+\epsilon=2d-3\epsilon,\\
 &p_1=4H_0^2+2(\deg E_n)H_0 F-(2H_0+\epsilon F)^2=-2d H_0 F .
 \end{split}
\]
This gives the identities of Corollary~\ref{marking} on each
model. We prove independence of the marking in
Section~\ref{comparison}.

\subsection{Geometric fixed point data}\label{geometric}
We must match the embedded surface and the Euler class from
below. Identify the critical reduction with the Hirzebruch
surface \(\mathbb F_\sigma=\PP(\OO\oplus\OO(\sigma))\) with a
fixed K\"ahler form of areas \(U=b+da/2\) on \(B\) and \(a\)
on \(L\). Indeed \(U>a>0\) since \(d\ge2\), so this class is
K\"ahler. To justify the symplectic identification, follow
the path of reduced forms in Section~\ref{walllocal} from a
small positive distance above the minimum. There one can use
a split holomorphic normal bundle with degrees differing by
\(\sigma\), by classification of smooth complex bundles on the
sphere. With a Hermitian Chern connection the local reductions
are K\"ahler for small distances, by the normal form (the
relative curvature is positive vertically). Twisting identifies
their projective bundle with \(\mathbb F_\sigma\). Thus the
critical form and the chosen form are deformation equivalent,
by this path and a K\"ahler segment, and cohomologous. They
are isotopic by \cite[Theorem 1.2]{McD}, since the surface is
rational. See also \cite{LM}. Their primitive square-zero
classes of positive area have distinct areas \(a,(1+\sigma)U\).

\begin{lem}\label{match}
\statementbookmark[3]{Lemma \thelem. Matching embedded bisections}
On this surface any two connected embedded symplectic curves
of class \(2B+dL\) are carried to each other by a symplectomorphism
acting trivially on homology.
\end{lem}
\begin{proof}
Under the standard ruling the degree of either curve is
\((2B+dL)\cdot L=2\), regardless of \(d\), and its Chern
pairing is \(4+2d>0\).

Apply Siebert--Tian \cite[Theorem B]{ST}. The ambient form is
already K\"ahler, the surface is connected and its relative
degree is at most seven. We use their symplectic isotopy to a
holomorphic curve for a tamed integrable ruling. More precisely,
in the proof of Theorem B on pp.~1017--1018 of \cite{ST}, the
ruling is obtained by Proposition 1.7 in the original fiber class,
and the endpoint is tamed and fibered by condition (i) of that
proof. Here and below an isotopy through embedded symplectic curves
extends to an ambient Hamiltonian isotopy \cite[Proposition 0.3]{ST}.
Indeed, take the symplectic normal component \(v_s\) of the
velocity. Prescribe a Hamiltonian vanishing on the moving curve
with differential \(-\iota_{v_s}\omega\) there. This covector
annihilates the tangent space, so fiberwise linear extension in a
smooth family of tubular neighborhoods followed by a cutoff gives
such a Hamiltonian. Its flow tracks the curves as sets.

We include the comparison of possible integrable endpoints.
The holomorphic ruling has fiber class \(L\). Thus its surface
is \(\PP(E)\) over \(\PP^1\), where, after twisting,
\(E=\OO(r)\oplus\OO(\sigma-r)\), \(r\geq\sigma\).
Here one uses splitting on the projective line and the parity
of the intersection form. To obtain the projective bundle, take
a line bundle of fiber degree one. Its direct image has rank
two by base change, and relative evaluation identifies each
fiber with a projective line. Such a bundle exists by the
exponential sequence since \(H^2(\OO)=0\) by the ruling.
Write \(\xi=c_1(\OO_{\PP(E)}(1))\) and \(f=\PD(L)\). Then
\(\PD(B)=\xi+\sigma f/2\) since \(\xi^2=-\sigma,\ \xi(L)=1\).
The section given by \(\OO(r)\) has class \(B-(r-\sigma/2)L\).
Its positive area and nonnegative intersection with the
irreducible holomorphic bisection give
\[
          U>(r-\sigma/2)a,\qquad d+\sigma\ge2r.
\]
The bisection is a divisor of class \(2\xi+(d+\sigma)f\).
The Picard group is generated by the two indicated bundles.

For \(r>\sigma\), deform \(E\) to \(\OO\oplus\OO(\sigma)\)
by scaling an extension of \(\OO(r)\) by \(\OO(\sigma-r)\)
with this middle bundle. Binary forms of degrees \(r,r-\sigma\)
without a common zero give the quotient map. The bisection
extends over a small disk since
\[
 H^1(\PP^1,\operatorname{Sym}^2 E^*\otimes\OO(d+\sigma))=0 .
\]
Indeed the smallest summand degree is \(d+\sigma-2r\), so
cohomology and base change apply, and smoothness is open.
Nonzero parameters give the balanced bundle. The class
\(a\xi+(U+\sigma a/2)f\) stays K\"ahler since \(\xi+rf\)
is generated and relatively very ample and \(U>(r-\sigma/2)a\).
On the initial surface join the tamed form to a cohomologous
K\"ahler form by their segment, which tames the integrable
structure throughout. Take a smooth family of K\"ahler forms in
the given class over a short parameter interval, using local
metrics with positive combined curvature. On \(\mathbb F_\sigma\)
join the resulting form to our fixed one by a K\"ahler segment.
For \(r=\sigma\) only the comparisons of forms are needed.

In a smooth trivialization these paths have constant cohomology.
Moser's theorem pulls the varying curves back to a symplectic
isotopy for a fixed form, so the same isotopy extension gives a
symplectomorphism of pairs. On \(\mathbb F_\sigma\) the smooth members
of the complete linear system belong to a connected Zariski
open subset of projective space and hence are symplectically
isotopic for the fixed form. This compares the two given pairs.
The resulting map preserves \(B,L\) by their unequal areas.
\end{proof}

We apply Kessler--Wardenski \cite[Theorem 1.10(i)]{KW}
(Theorem 1.11(i) in the journal). Using the preprint numbering,
we check its hypotheses for the action and the model.
\begin{enumerate}[label=\textup{(\roman*)}]
\item Both spaces are compact, simply connected and semifree.
The critical values coincide. The dimensions of the extrema
match, and the middle fixed surfaces are diffeomorphic with the
same index. This is the required \(*\)-small data. There is
one interior level, simple since it contains just one component.
\item Every four-dimensional reduction, including the critical
one, is a symplectic rational surface in their sense. Indeed
\(A_\pm+m_\pm\delta>\delta\) throughout by linearity and the
endpoint inequalities at \(0,a\). The comparison with a K\"ahler
form on \(\mathbb F_\sigma\) above thus applies at every such level.
For \(\sigma=0\) use the split form. For \(\sigma=1\) the disjoint
sections of squares \(1,-1\) realize the line and exceptional
classes of a blowup form. On each closed regular interval we have a smooth family on
\(S^2\times S^2\) or the one-point blowup of \(\C\PP^2\),
rigid by \cite[Theorem 1.13]{KW}.
This verifies their Setting 1.8 at every critical value.
\item At the middle level, Lemma~\ref{match} supplies the
symplectomorphism taking the embedded fixed surface to the
embedded fixed surface. By \eqref{areas} the Euler class
\(e_-\) pairs with \(B,L\) as \((-m_-,-1)\) on both sides
of this comparison. The map intertwines it integrally as
\(H^2(W;\Z)\) is free. This verifies the full data of
\cite[Definition 1.5]{KW} at the designated level.
\end{enumerate}
The theorem therefore gives an equivariant symplectomorphism.
Conversely the ordered moment lengths and extremal areas recover
\(a,b,n\), and \(b_3\) recovers \(g\). This proves the equivariant
assertion of Theorem~\ref{class}. Pulling the projective complex
structure back by the equivariant symplectomorphism makes the
original form \(\omega\) K\"ahler.

\section{Forgetting the circle}\label{unmarked}
We compare all the models for given \(g,\sigma,a,b\) in their common
range. We can assume \(n\geq0\), since interchanging \(u,w\)
changes the sign of the parameter. We deform the quadric bundles
preserving the tautological and base classes. The goal is
\(n=\epsilon/2\). Here a deformation need not keep a circle action.
For fixed \(n\) the choices of \(f_\epsilon,h_{2d-\epsilon}\)
form a nonempty Zariski open subset of an affine space (with
\(f_0=1\)), hence are path connected.

\subsection{Integral parameter}
Suppose \(\epsilon=0\).
First suppose \(n\ge2\). The first three summands of \(E_n\)
are the trace-free endomorphisms of
\(W=\OO\oplus\OO(n)\), with ternary form the determinant in
suitable coordinates. In the space of extensions of \(\OO(n)\)
by \(\OO\), the split bundle deforms to
\(\OO(1)\oplus\OO(n-1)\). Indeed two sections of these
summands without common zero give the required exact sequence.
Scale its extension class from zero to one. All nonzero scalar
multiples give isomorphic middle bundles. Taking trace-free
endomorphisms, leaving \(\OO(-d)\) and \(h_{2d}\) unchanged, deforms
the quadrics to \(Q_{g,n-2}\). Repeat to reach \(Q_{g,0}\) or \(Q_{g,1}\).

The step just described preserves the parity of \(n\).
For \(n=1\) use the last summand as well. Take a nonzero class
\(\xi\in H^1(\OO(-d-1))\), represented on the overlap of the two
standard affine charts of the base. On this overlap the nilpotent
endomorphism
\[
                  N(u,v,w,r)=(-2h_{2d}\xi r,0,0,\xi w)
\]
is skew for the quadratic form \(uw-v^2+h_{2d}r^2\). Multiply the
gluing isomorphism by \(\exp(tN)\). This defines bundles \(E(t)\)
carrying the same local quadratic forms with the same simple
discriminant. The first two summands form an unchanged subbundle,
and the quotient is an extension of \(\OO(1)\) by \(\OO(-d)\)
of class \(t\xi\). Twisting by \(\OO(-1)\), the constant section
of the quotient line has nonzero connecting image for \(t\ne0\).
Thus \(H^0(E(t)(-1))=0\). By splitting on the projective line,
all summands of \(E(t)\) have nonpositive degree for \(t\ne0\).

We explain why every quadric with simple discriminant and
nonpositive bundle summands of total degree \(-d\) connects to
\(Q_{g,0}\). For a fixed such bundle \(E'\), the locus of forms in
\(H^0(\operatorname{Sym}^2 E'^*)\) with simple discriminant
is Zariski open and hence connected when nonempty. For a pair
of summands of degrees \(i<j-1\), deform them to degrees
\(i+1,j-1\) by the same extension argument. The given quadratic
form extends over a small parameter disk, since
\(H^1(\operatorname{Sym}^2 E'^*)=0\) and base change applies.
Simplicity of the discriminant persists. Repeat to reach the
unique balanced splitting, whose degrees differ by at most one.
The sum of the squares of the summand degrees drops strictly
at each step.
Doing this from both starting bundles and connecting on the
balanced bundle proves the assertion.

\subsection{Half-integral parameter}
Suppose \(\epsilon=1\), and put \(j=n+1/2\).
If \(j\geq2\), we lower \(j\) by one. Keep the last summand
and its form unchanged. On the ternary bundle
\[
       \OO(1-j)\oplus\OO\oplus\OO(j),\qquad
       q=uw-f_1v^2\ \text{ with values in }\ \OO(1),
\]
let \(p\) be the simple zero of \(f_1\). Use the complement of
\(p\) and a disk about \(p\) with compatible frames and coordinate
\(z=f_1\). After the old transition into the disk frame apply
the following change on the punctured disk, depending on \(\lambda\):
\begin{equation}\label{transition}
   (u,v,w)\longmapsto
   (u+2\lambda v+\lambda^2 w/z,\ v+\lambda w/z,\ w).
\end{equation}
It has determinant one and preserves \(uw-zv^2\), so we have a
holomorphic family with constant discriminant and original central
fiber.

For \(\lambda\ne0\) the line \(T=\OO(j)(-p)\) embeds as an
isotropic subbundle. Off \(p\) use the old \(w\)-summand.
Near \(p\) a generator was \((0,0,z)\) before \eqref{transition},
and now is \((\lambda^2,\lambda,z)\). It is nonzero at \(p\)
and does not lie in the radical there. Pairing with \(T\)
therefore surjects onto \(T^*\otimes\OO(1)=\OO(2-j)\).
The quotient \(T^\perp/T\) has degree zero by taking degrees.
The two extensions in this filtration split as vector bundles,
since
\[
 H^1(\OO(j-1))=H^1(\OO(2j-3))=H^1(\OO(j-2))=0 .
\]
The splitting can be made orthogonal to a hyperbolic plane.
Indeed choose a lift of the paired quotient and subtract a map
to \(T\) to make it isotropic, using half its self-pairing and
the perfect cross pairing. The complement is trivial and carries
a form with sole zero \(p\) of order one, hence a scalar multiple
of \(f_1\). Rescaling gives the original ternary expression with
\(j\) replaced by \(j-1\). Iterating reaches \(j=1\).
The maximum summand degree has never increased.

\subsection{Symplectic comparison and the marking}\label{comparison}
These deformations are proper submersions since every discriminant
is simple. In each fiber the class \(aH+bF\) is K\"ahler, by
the maximum summand bounds above. Along a parameter interval
choose smooth families of forms in this class. Locally one can
extend the metrics on the two line bundles giving positive
combined curvature on a fiber, and positivity persists nearby.
A partition of unity on the parameter interval combines the
fiberwise forms. At a common endpoint two K\"ahler representatives
join by their linear segment. In a smooth trivialization the
cohomology classes are constant, so Moser's theorem gives the
required symplectomorphisms.

For fixed \(g,\sigma\) any two models admit a common choice of \(a,b\)
by taking \(b/a\) large. Thus there is only one oriented smooth type for each
\(g,\sigma\), distinguished by \(b_3\) and the spin condition.
Type II cannot occur on these manifolds by \(F^2=0\) and
Theorem~\ref{automatic}.
Every orientation-preserving diffeomorphism between models
preserves the indicated marking.
Indeed the identities \eqref{wall} on the models show that \(F\)
spans the only square-zero line, and
the sign is determined by positivity of \(Z^2F\). The nonzero
Pontryagin pairing determines the coefficient of \(Z\) in its image
and the cube then fixes the coefficient of \(F\). Consequently
different \((a,b)\) give different symplectomorphism types.
This finishes Theorem~\ref{class} and Corollary~\ref{marking}.

\begin{cor}\label{count}
\statementbookmark[3]{Corollary \thelem. Counting circles}
On \(N_{g,\sigma}\) the classes containing a form with a nontrivial symplectic
circle action are precisely \(aH+bF\) with
\(a>0,\ b>\epsilon a/2\). For a form admitting such an action, write
\(t=b/a\). The numbers of symplectic conjugacy classes are
\[
\begin{array}{c|cc}
 &\text{parametrized effective circles}&\text{circle subgroups}\\\hline
 \epsilon=0& 2\lceil t\rceil-1 &\lceil t\rceil\\
 \epsilon=1&2\lceil t-1/2\rceil&\lceil t-1/2\rceil .
\end{array}
\]
\end{cor}
\begin{proof}
Every admissible model transports to the given form by the
symplectic comparison. Count the parameters in \eqref{params},
identifying \(n\) with \(-n\) for unparametrized subgroups.
\end{proof}
For a four-dimensional analogue of the counting argument, see
Karshon \cite[Theorem 2]{Kar} on maximal tori of Hirzebruch surfaces.

\section{Consequences for rotations}\label{rotations}
\begin{proof}[Proof of Theorem~\ref{groups}]
A torus of rank at least two has a primitive circle with some
normal weight of magnitude greater than one at a torus fixed
point. Indeed the action is Hamiltonian, so a torus fixed point
exists, and a nonzero integral weight takes arbitrarily large
values on primitive lattice elements. Effectiveness and
Theorem~\ref{automatic} rule this out. The compact connected
rank-one groups are \(S^1,\mathrm{SU}(2),\SO(3)\).
For an effective \(\mathrm{SU}(2)\)-action, a maximal circle
has a nonzero moment value at some extremum for the equivariant
group moment map. The point cannot be group-fixed since the
only coadjoint fixed value is zero. The orbit tangent plane then
has weight of magnitude two, again impossible. Here equivariance
follows by averaging the moment map, which exists since \(b_1=0\).

The Weyl element of an extending rotation group exchanges the
extrema. This rules out type II and forces \(n=0\) in type I. Conversely \(n=0\) forces \(\epsilon=0\).
In \eqref{model} the compact rotation group of the nondegenerate
ternary form \(uw-v^2\) can be chosen to contain the indicated
circle. Average the K\"ahler form over that group and transport
the action by equivariant uniqueness. For \(\epsilon=0\) the parameter
zero occurs on every symplectic manifold in Theorem~\ref{class}.
If \(\epsilon=1\), no maximal circle could have parameter zero.

For even \(g\) in the spin case, \(Z^3=5-g\) is odd. The evenness assertion in
\cite[Corollary 8.3]{Shen} applies since the manifold is spin
with \(b_1=0,\ b_2=2,\ b_3>0,\ F^2=0,\ Z^2F\ne0\).
An effective smooth \(\SO(3)\)-action would force every integral
triple product to be even, a contradiction.
\end{proof}

\begin{cor}[An unmarked existence criterion]\label{existence}
\statementbookmark{Corollary \thelem. An unmarked existence criterion}
A closed connected oriented smooth spin six-manifold with
\(b_1=0,\ b_2\leq2,\ b_3=2g>0\) admits a symplectic form inducing
its orientation with a nontrivial symplectic circle if and only if
it is simply connected, has torsion-free integral cohomology and
admits an integral basis \(Z,F\) in degree two with \eqref{wall}.
\end{cor}
\begin{proof}
Apply Theorem~\ref{automatic} and Corollary~\ref{marking} in
one direction, and Wall's classification \cite{Wall} and \eqref{model} in the other.
\end{proof}

Write \(M_{k,g}\), when using this notation, for a closed
simply connected oriented spin six-manifold with free integral
cohomology, \(b_3=2g\), and integral basis \(H,F\) of \(H^2\)
satisfying \(H^3=4k,\ H^2F=2,\ F^2=0,\ p_1H=-8k,\ p_1F=0\),
where \(k,g\geq1\). If it admits a symplectic circle the divisibility
of the Pontryagin functional gives \(8k=4(g+1)\).
Conversely for \(g=2k-1\) put \(Z=H+(1-k)F\). Thus the circle
criterion on this family follows from the classification.
For \(g=2\) the smallest half-integral model is
\[
     uw=f_1v^2-h_5r^2
   \quad\text{in}\quad
     \PP(\OO\oplus\OO\oplus\OO(1)\oplus\OO(-2)).
\]
It has \(Z^3=3,\ p_1Z=-12\). It carries projective Hamiltonian
circles but no effective smooth rotation group.

Finally no form in type I is positive monotone.
On the simply connected model, equality of real degree-two
classes can be tested on spheres by Hurewicz. Here
\(c_1=2H+(2-d)F\), and \(b>0\) excludes a positive multiple.

\subsection{Scope of the hypotheses}
Blow up a spin model at a point of the middle fixed curve. It
is still spin since the canonical class changes by twice the
exceptional divisor. It has \(b_2=3\), the same \(b_3\), and a
projective circle action. The old tangent weights \((-1,0,1)\)
give a weight of magnitude two in the exceptional plane. Thus the
bound on \(b_2\) is sharp for automatic semifreeness. The condition
\(b_3>0\) is also necessary, as diagonal actions on \(\PP^3\)
show. Spin is unnecessary for semifreeness. It ensures
type I and even normal degrees there. Common weight-sum parity
already ensures type I. For example in \eqref{model} take
\(d\ge3\) odd, \(\epsilon=n=0\). The three sums are even, but
\(c_1=2H_0+(2-d)F\) has odd degree on either section.

Type II occurs for every \(m\ge3\). Scale one coordinate of
\(\PP^3\) and blow up a smooth degree-\(m\) curve in the pointwise
fixed plane. The fixed locus consists of the opposite point,
the strict transform of the plane and the other fixed section
over the curve in the exceptional divisor. Indeed the two
normal directions along the curve have weights zero and one.
The blowup formula gives \(b_1=0,\ b_2=2,\ b_3=(m-1)(m-2)\)
and \(c_1\) pairs to one with an exceptional fiber. This action
is semifree. Our K\"ahler realization theorem concerns type I.

\section{The given complex structure}\label{complex}
In type I there is a finer classification if the circle preserves an
integrable structure tamed by a symplectic form. Taming means
\(\omega(v,Jv)>0\) for \(v\ne0\). In this section the taming form
need not initially be invariant. Here \(n\) is intrinsic to the
parametrized holomorphic circle since the normal bundle at the
fixed curve of weights \((1,1)\) has degree \(2n-d\).
Equivalence is equivariant
biholomorphism with the parametrization of the circle fixed.

\begin{result}[Holomorphic circles]\label{holomorphic}
\statementbookmark{Theorem \theresult. Holomorphic circles}
Let \(X\) be a compact connected complex threefold satisfying the
Betti number conditions \eqref{hyp}. Suppose \(X\) admits a taming
symplectic form and an effective holomorphic circle of type I
(equivalently, with no four-dimensional fixed component). Then \(X\)
is rational and projective. For fixed \(g,\sigma,n\) as in \eqref{params}
the equivariant biholomorphism classes are exactly the data
\begin{equation}\label{pair}
        h:C\longrightarrow\PP^1,\qquad
        \mathcal L\in\operatorname{Pic}^{\,2d-2n}(C),
\end{equation}
where \(h\) is a connected smooth genus-\(g\) double cover,
up to isomorphisms of double covers carrying the indicated line
bundles to one another. The base may move by a projectivity.
For every such pair the K\"ahler cone is exactly
\(aH+bF,\ a>0,\ b>|n|a\).

A holomorphic extension of the circle to \(\SO(3)\) exists precisely
when
\begin{equation}\label{holext}
                 n=0,\qquad \mathcal L\simeq h^*\OO(d).
\end{equation}
Thus even at \(n=0\) the holomorphic extension condition has
codimension \(g\), while the circle extends symplectically for
every invariant K\"ahler form.
\end{result}

\subsection{The two open normal bundles}
Average a taming form. It still tames \(J\), hence is symplectic.
Apply Theorems~\ref{automatic} and \ref{class}. The complex
orientations and weight bundles agree up to equivariant homotopy
with those for an invariant compatible structure. Indeed the
segment from \(\omega\) to its \(J\)-invariant part consists of
nondegenerate invariant forms. Apply polar decomposition along
the segment with a \(J\)-Hermitian invariant metric chosen to
be the metric of the \(J\)-invariant part. Closedness along
this segment is unnecessary. In particular each extremal complex curve
is a projective line. The holomorphic action extends to
\(\C^*\) by the complete commuting infinitesimal fields on the
compact manifold. Along positive real scaling the moment increases
strictly on moving orbits, since with the usual sign convention
the derivative is a positive multiple of \(\omega(X_0,JX_0)\)
for the circle field \(X_0\). This is the tame orbit
monotonicity also used in \cite[\S\S2--3]{TW}.

We spell out the attracting-set argument, since projectivity is
part of the conclusion. Every orbit has a point limit at each
end. The forward limit set is invariant under real scaling,
and the moment is constant on it by monotonicity and compactness.
Consequently every accumulation point is fixed. Use holomorphic circle-linear coordinates about
such a point, obtained by averaging a coordinate map.
For forward flow any expanding coordinate must vanish on the
approaching orbit. Otherwise a sequence entering arbitrarily close
to the point exits a smaller polydisk at a fixed nonzero expanding
radius. The contracting coordinates tend to zero there, giving a
nonfixed accumulation point. When the expanding coordinates
vanish, convergence follows in the chart. Reverse the argument at
the other end.

Write \(S_\pm\) for the extremal curves, \(V_\pm\) for their complex
normal bundles and \(U_-,U_+\) for their basins at zero and infinity.
Then
\[
                  U_-\simeq V_-,\qquad U_+\simeq V_+ .
\]
Indeed near either extremum the two moving coordinates have the
same weight of magnitude one. Equivariant holomorphic coordinate
changes have base terms independent of the moving coordinates
and fiber terms linear in them, by power series. These charts
extend to the basins by scaling, with the same transitions.
More explicitly, identify the germ near a fixed curve with its
normal bundle by normalizing these linear terms to the normal
derivative. For a given point, scale into the germ, apply this
identification and undo the scaling in the bundle. Further
contraction does not change the answer, and the reverse procedure
on vectors gives the holomorphic inverse.
Every moving orbit has at least one extremal endpoint. Thus
\(U_-\cup U_+=X\setminus C\).

\subsection{The common ruled surface}\label{directions}
Let \(W_\pm=\PP(V_\pm)\) with tautological lines \(P_\pm\).
Off the zero sections the two basins are principal \(\C^*\)-bundles over these surfaces, with opposite scalar actions.
Directions in \(U_-\cap U_+\) give an identification of open
subsets of \(W_-,W_+\). We show that it extends and preserves
the two rulings.

\begin{lem}\label{ext}
\statementbookmark[3]{Lemma \thelem. Extending the direction spaces}
There are embeddings \(C\hookrightarrow W_\pm\) with images
the missing directions. The identification of their complements
extends to a biholomorphism \(\Phi:W_-\to W_+\) agreeing with
these embeddings. The normal bundle of either embedded curve
is the tensor product of the two weight lines along \(C\) in \(X\).
\end{lem}
\begin{proof}
Use local holomorphic coordinates \((s,x,y)\) along \(C\)
of weights \(0,1,-1\) and put \(t=xy\).
In a sufficiently small chart a point belongs to \(U_-\)
exactly when \(y\ne0\), and to \(U_+\) exactly when \(x\ne0\).
Indeed on the backward exit at a small fixed \(y\)-radius
the moment is strictly below zero, by continuity from the axis
\(x=0\), after shrinking the base disk and bounding \(|xy|\).
The only possible backward endpoint is then the minimum.
For \(y=0\) the backward limit lies on \(C\). The forward
argument is identical. Each point of \(C\) has just one orbit
incident from each side, since an orbit tending to it eventually
lies on the corresponding punctured axis in this chart.

Use \(v_\pm\) for the two normal bundle coordinates given by
the basins. In the respective domains they have the form
\begin{equation}\label{vectors}
             v_-=A(s,t)/y,\qquad v_+=B(s,t)/x .
\end{equation}
For example fix \(y=y_0\ne0\) small and set
\(A(s,t)=y_0v_-(s,t/y_0,y_0)\). Equivariance gives the formula
where \(y\ne0\), since in a polydisk the points with fixed
\(s,t\) and \(y\ne0\) are connected by the local action.
The vectors \(A,B\) are holomorphic and nonzero even at \(t=0\).
The maps \((s,t)\mapsto[A]\) and \((s,t)\mapsto[B]\) to the
direction spaces are local biholomorphisms since the fixed
nonzero coordinate slices are transverse to the complex orbits.
At \(t=0\) the maps on \(C\) are injective by uniqueness of the
orbit endpoint, hence embeddings by compactness. All missing
directions arise this way by existence of limits. The coordinate
identifications agree on the dense open overlap, proving the
claimed extension and its inverse.

On a change of linearized chart the new coordinates have the form
\((s',x',y')=(f(s,t),x\,a(s,t),y\,b(s,t))\) by weights,
with \(a,b\) units. The new transverse coordinate is
\(t'=t\,a(s,t)b(s,t)\). This proves the normal bundle assertion.
\end{proof}

\begin{lem}\label{baseiso}
\statementbookmark[3]{Lemma \thelem. Preservation of the fibers}
The biholomorphism \(\Phi\) carries fibers to fibers.
\end{lem}
\begin{proof}
We avoid identifying the holomorphic transverse coordinate \(xy\)
smoothly with the radial coordinate used in symplectic reduction.
Instead restrict the equivariant class \(\widehat\omega\),
normalized to have weight zero at \(C\), to the two punctured
basins. Each retracts equivariantly to a free unit circle bundle.
The resulting classes \(\Omega_\pm\in H^2(W_\pm;\R)\) are
\begin{equation}\label{basinclasses}
           \Omega_\pm=\pi_\pm^*[\omega|_{S_\pm}]+a\,c_1(P_\pm^*),
\end{equation}
where \(\pi_\pm\) are the projections. Indeed the basin retracts
to its extremum, with weight \(a\) at the minimum and \(-a\)
at the maximum. On the punctured basin \(u\) descends to the
dual tautological class for positive scaling and its negative
for negative scaling. This follows by trivializing the pulled
back tautological line by its nonzero vector.

The classes agree on the common open quotient. They also have
the same restriction to \(C\), namely \([\omega|_C]\).
For the latter assertion, the punctured incident axes over \(C\)
are, near \(C\), punctured line bundles. This follows by setting
\(x=0\) or \(y=0\) in the transition formulas above. Pull back
to a small unit circle bundle there. Its map to \(X\) is
equivariantly homotopic by radial contraction to the projection
onto \(C\), where the weight was normalized to zero. On free
quotients the initial map is precisely the embedding of the
missing directions.

By the Thom sequence the difference \(\Omega_- - \Phi^*\Omega_+\)
is a multiple of \(\PD_{W_-}[C]\). Its restriction to \(C\)
vanishes, whereas \(C^2=4d>0\) by Lemma~\ref{ext} and
\eqref{fixeddata}. Hence the difference is zero. On either
ruled surface \eqref{basinclasses} has values \(a\) and
\(A_\pm+a m_\pm=b+da/2>a\) on the fiber and the rational square-zero
class \(B_\pm\). Here \(\deg V_\pm=-2m_\pm\), so the calculation is
just the projective bundle relation. The fiber is consequently
distinguished among the primitive integral square-zero
classes, the other positive one being \((1+\sigma)B_\pm\). Its image
has degree zero over the other base, hence is a fiber by
holomorphicity.
\end{proof}

Identify the bases by the resulting biholomorphism of projective
lines, and write \(W\) for the common ruled surface with
projection \(\pi\).

\subsection{Reconstruction across the middle curve}
Set \(V=V_-\). Since the two tautological lines have the same
fiber degree, \(P_+=P_-\otimes\pi^*T^{-1}\) for a line bundle
\(T\) on the base. Pushing forward the duals gives
\(V_+=V\otimes T^{-1}\). Use this identification induced by the tautological isomorphism,
so the same vector direction occurs in both factors after
trivializing \(T\). The degrees in \eqref{fixeddata} give
\[
                   \deg V=2n-d,\qquad T\simeq\OO(2n).
\]
Off \(C\subset W\) the tensor \(v_-\otimes v_+\) is independent of
the point on the complex orbit. By \eqref{vectors} it has a simple
pole along \(C\) and no zeros. Its inverse gives
\[
 q\in H^0(W,(P_-\otimes P_+)^*)=
 H^0(\PP^1,\operatorname{Sym}^2V^*\otimes T),\qquad (q=0)=C .
\]
In particular \(C\) is a bisection. Since it is irreducible and
has positive genus it contains no fiber. Hence its projection is
a finite double cover \(h\).

The recovered equation is
\begin{equation}\label{generalmodel}
     X\simeq\{uw=q(z)\}\subset\PP(\OO\oplus V\oplus T),
     \qquad [u:z:w],\quad \text{weights }(-1,0,1).
\end{equation}
Indeed on the chart \(u=1\) take \(z=v_-\) and \(w=q(v_-)\).
On the overlap the other normal coordinate is
\(v_+=v_-/q(v_-)\), precisely the tensor relation. To check the
extension across \(C\), trivialize \(T\) and write \(B=cA\) in
\eqref{vectors}, with \(c\) a unit. Then \(q(A)=t/c\), and the
map in homogeneous coordinates is
\[
                          [y:A(s,t):x/c(s,t)] .
\]
Indeed \(y(x/c)=q(A)\). In the chart where the direction
of \(z\) is \([A(s,t)]\), normalize \(z=A(s,t)\). The remaining
coordinates satisfy \(uw=t/c(s,t)\). The inverse is given by
\(y=u,\ x=c(s,t)w\), using the local coordinates \((s,t)\)
of the direction \([z]\). These local maps coincide on overlaps
by equality on the dense complement. The two affine charts
give the isomorphism off \(C\) and the displayed maps identify
the two copies of \(C\) bijectively. This proves \eqref{generalmodel}. The bundles on the
projective line split and the holomorphic coefficients are
algebraic, so \(X\) is projective. Its open vector bundle gives
rationality.

\subsection{The line bundle parameter}
Set \(\mathcal L=P_-^*|_C\). With \(\xi=c_1(P_-^*)\) on \(W\)
its degree is
\[
                 \xi\cdot(2\xi+\pi^*c_1(T))
                   =-2\deg V+2n=2d-2n .
\]
The exact restriction sequence gives \(h_*\mathcal L=V^*\),
because the kernel before pushforward has fiber degree \(-1\)
and both its direct images vanish.

Conversely from \eqref{pair} take \(V=(h_*\mathcal L)^*\).
Riemann--Roch gives \(\deg V=2n-d\). Relative evaluation embeds
\(C\) in \(\PP(V)\), since the complete space of sections on
each length-two fiber embeds that fiber, also at a branch point
where its algebra is \(\C[\tau]/(\tau^2)\). More explicitly the
evaluation is onto by finite flat base change. The resulting map
is proper and quasi-finite, hence finite. The cokernel of its
structure-sheaf map vanishes on every base fiber by finite base
change and hence everywhere by Nakayama's lemma. The image has
relative degree two. The preceding intersection calculation then
identifies its divisor bundle as \(\OO_W(2)\otimes\pi^*\OO(2n)\).
Thus \(q\) is determined
up to a scalar, absorbed by rescaling \(w\). Equation
\eqref{generalmodel} is smooth by the smoothness of this divisor,
and has the three stated fixed curves. The sections have
normal bundles \(V\) and \(V\otimes T^{-1}\), so the parameter
is the prescribed signed \(n\). An equivariant projective
embedding after a large base twist supplies a Hamiltonian
K\"ahler form. Its first Chern class is
\(2\xi_X+(2+2n-d)F\), with \(\xi_X\) the dual tautological class
of the ambient projective bundle restricted to the equation.
Modulo two this is \(\sigma F\) and the Morse calculation
gives \eqref{hyp}.
All data were recovered from the two basins of the parametrized
action, so this construction proves both directions of the
equivalence rule.

Write \(V=\OO(i)\oplus\OO(j)\) with \(i\geq j\).
The coefficient of the square on \(\OO(i)\) cannot vanish
identically, since its section would lie in \(C\). Hence
\(2i\leq2n\). The largest ambient summand degree is
\(\max(0,2n)\), and \(H=\xi_X+nF\) by adjunction and the marking.
Here the base class is primitive by either section and has
square zero with \(\xi_X^2F=2\), identifying its sign in
\eqref{wall}.
For integral \(N>\max(0,2n)\), the ample class \(\xi_X+NF\)
has linearization of weights \(1,0,-1\) at the three curves.
This gives the bandwidth assertion of the introduction.
Global generation as in Section~\ref{models} proves sufficiency
of \(a>0,\ b>|n|a\) for the K\"ahler cone. Positivity on a fiber
and the two sections proves necessity. In particular every
averaged taming class here has a K\"ahler representative.
In fact the original taming class is unchanged by averaging
since the circle is connected.

\subsection{Extension of the given holomorphic action}
If there is a holomorphic rotation extension, average a K\"ahler
form over it. Theorem~\ref{groups} gives \(n=0\). At the minimum
the orbit is two-dimensional by the nonzero moment value. A
positive root vector of the complexified Lie algebra therefore
gives a nonzero holomorphic section of \(V\). Indeed the tangent
weights are \(0,1,1\), the negative root evaluates to zero, and
the infinitesimal action is nonzero. Now \(\deg V=-d\) and
\(V\simeq V^*\otimes\det V\), so
\[
        H^0(\PP^1,V)=H^0(C,\mathcal L\otimes h^*\OO(-d)).
\]
The line on the right has degree zero. A nonzero section forces
\eqref{holext}. Conversely under that condition the trace splitting
\(h_*\OO_C=\OO\oplus\OO(-d)\) gives
\(V=\OO\oplus\OO(-d)\). The square coefficient on the trivial
summand is a nonzero constant. Completing the square gives
\(uw=v^2-h_{2d}r^2\), with the indicated holomorphic rotation
extension. For a fixed cover and \(n=0\) the parameter space before
finite automorphisms is a translate of the \(g\)-dimensional
Jacobian and the extension locus is a point. The automorphisms
of the double cover form a finite group, since \(2g+2\geq4\).
This proves Theorem~\ref{holomorphic}.

\section{Forgetting the holomorphic action}\label{aut}
For a more symmetric parameter put
\[
       \mathcal A=\mathcal L\otimes h^*\OO(2n-d)\in
                      \operatorname{Pic}^{\,2n}(C).
\]
By the projection formula \(V\simeq h_*\mathcal A\), since
\(V^*\otimes\det V\simeq V\). At \(n=0\) the new parameter belongs
to the Jacobian, with zero the holomorphic extension locus.

\begin{result}[Connected automorphisms]\label{autthm}
\statementbookmark{Theorem \theresult. Connected automorphisms}
After possibly reversing the circle take \(n\geq0\). For the
threefold in Theorem~\ref{holomorphic} one has
\[
 \operatorname{Aut}^0(X)\ \cong\
 \begin{cases}
    \mathrm{PGL}_2(\C), & n=0,\ \mathcal A\simeq\OO_C,\\
    \C^*\ltimes H^0(C,\mathcal A), &\text{otherwise}.
 \end{cases}
\]
The second factor in the second line is additive with scalar action.
Consequently the underlying complex threefolds, up to biholomorphism,
are classified by \(n\geq0\), the double cover and
\(\mathcal A\in\operatorname{Pic}^{2n}(C)\), modulo isomorphisms
of double covers. Their parameter dimension for fixed \(g,\sigma,n\) is
\(3g-1\). The locus admitting any holomorphic rotation group
has dimension \(2g-1\) and occurs only for \(n=0\).
\end{result}

The parameter \(\mathcal A\) also has a description in terms
of lines on quadrics. Let \(p:X\to\PP^1\) be the projection
in \eqref{generalmodel}. Write \(\mathcal R\) for the relative
Hilbert scheme of lines in its fibers. Recall that this is a
ruled surface over the discriminant cover \cite[\S3]{HT}.
The general description by a projectivized Clifford ideal
in \cite[Lemma 3.2]{Xie} applies here since all quadrics have
corank at most one and the \(u\)-section avoids the vertices.
We describe its splitting and fix the labeling of the two rulings.

\begin{lem}\label{lines}
\statementbookmark{Lemma \thelem. The relative scheme of lines}
Label a ruling by the direction \(D\subset V_b\) of its line
through the \(u\)-section in the fiber over \(b\). This identifies
the discriminant cover with \(h:C\to\PP^1\), and
\[
            \mathcal R \simeq \PP_C(\OO_C\oplus\mathcal A).
\]
The sections defined by the two summands parametrize the lines through the
\(u\)- and \(w\)-sections, respectively. On the complement of
the second section the circle scales \(\mathcal A\) with weight one.
\end{lem}
\begin{proof}
Locally write \(q=z_1^2-fz_2^2\) by completing the square, possible
since the fiber forms are nonzero. The cover has equation \(c^2=f\),
with \(D\) given by \(z_1=c z_2\). Any line missing the \(w\)-section
has coordinates \(u,z_2\), since their only common zero on the quadric is
the point of that section. Substituting general linear expressions
for \(z_1,w\) into \(uw=q(z)\) gives precisely
\[
            z_1=xu+c z_2,\qquad w=x^2u+2cxz_2,\qquad c^2=f .
\]
These are equations of the line chart as a scheme, also at \(f=0\).
For the lines missing the \(u\)-section interchange \(u,w\).
The charts cover since no line joins the two sections. On the
overlap the new parameters are \(x^{-1},-c\), so the second chart
uses the covering involution to give the same label.

In the first chart the parameter \(x\) is intrinsically the class
of \(z\) modulo \(D\) at any point with \(u=1\) on the line.
Thus that chart is the total space of \(h^*V/D\), where the
tautological subbundle \(D\) on \(C\) is \(\mathcal L^{-1}\).
Its quotient is \(h^*\det V\otimes\mathcal L=\mathcal A\).
The reciprocal transition gives the stated completion, and
normalizing \(u=1\) gives the asserted weight.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{autthm}]
Since \(X\) is projective with \(b_1=0\), a line bundle is
determined by its Chern class. The connected group acts trivially
on integral cohomology, so preserves the base system \(|F|\) and
the relative hyperplane line bundle. The former recovers \(p\)
since \(p_*\OO_X=\OO\) by the hypersurface sequence. The action
on the base fixes each of the \(2g+2\) branch values by connectedness,
since the corresponding fibers are exactly the singular ones.
It therefore fixes the base pointwise.

The group acts on \(\mathcal R\), because the relative hyperplane
degree is preserved. On each smooth quadric the two families of
lines are preserved individually by connectedness. Thus the action
on the cover is trivial, by density. It acts faithfully on
\(\mathcal R\), since every point in a smooth fiber is the
intersection of two of its lines. By Lemma~\ref{lines},
with \(\pi:\mathcal R\to C\), the relative Euler sequence gives
\[
 \pi_*T_{\mathcal R/C}
      \simeq \operatorname{End}(\OO_C\oplus\mathcal A)/\OO_C
      \simeq \OO_C\oplus\mathcal A\oplus\mathcal A^{-1}.
\]
Consequently \(1+h^0(\mathcal A)+h^0(\mathcal A^{-1})\) bounds
the dimension of the connected group. For \(n\geq0\) the last
term vanishes unless \(n=0\) and \(\mathcal A\) is trivial.
In that exceptional case the ternary rotation group
\(\SO_3(\C)\cong\mathrm{PGL}_2(\C)\) realizes the bound three.

Otherwise write \(B_q\) for the polarization with \(B_q(z,z)=q(z)\).
The additive group \(H^0(V)=H^0(C,\mathcal A)\) acts by
\[
 (u,z,w)\longmapsto
 (u,z+u\delta,w+2B_q(z,\delta)+u q(\delta)).
\]
These transformations preserve the equation and add their
parameters by polarization. On the affine chart of
Lemma~\ref{lines} they are translations by the image of
\(h^*\delta\) modulo \(D\). The action is faithful since on
a general fiber the two possible \(D\)'s have zero intersection.
Conjugation by the complexified circle scales the parameter
with weight one. This realizes the stated semidirect product
and attains the bound. In both cases the subgroup has full
dimension and is therefore open, hence the whole connected group.

In either group every compact circle subgroup is conjugate to
the indicated one. In the affine group average an orbit to get a
fixed point and translate it to zero. In \(\mathrm{PGL}_2\) lift
to the finite cover \(\mathrm{SL}_2\), average a Hermitian metric
and diagonalize the circle. Thus forgetting the action allows
only reversal in addition to the equivalences of Theorem~\ref{holomorphic}.
Under reversal \(n\) changes sign and
\(\mathcal L\) becomes \(\mathcal L\otimes h^*\OO(2n)\), by the
formula for \(P_+\). In terms of \(\mathcal A\) this replaces it by
\(\mathcal A\otimes h^*\OO(-2n)=\iota^*\mathcal A^{-1}\), where
\(\iota\) is the deck involution. Indeed adding a divisor of
\(\mathcal A\) to its conjugate gives the pullback of its pushforward.
This also accounts for the sign change of \(c\) between the charts
of Lemma~\ref{lines}. There is no further identification at zero.
Counting the \(2g+2\) unordered branch points modulo
projectivities and the dimension \(g\) of the Picard variety
gives the dimensions stated. They refer to parameter spaces
of isomorphism classes. Locally one may order the branch points,
fix the first three, and take the relative degree-\(2n\) Picard
variety of the resulting smooth family. The subsequent finite
identifications do not change dimension.
\end{proof}

\begin{cor}[Intrinsic extension criteria]\label{intrinsic}
\statementbookmark{Corollary \thelem. Intrinsic extension criteria}
For a parametrized circle as in Theorem~\ref{holomorphic}, let
\(N_C^+\) be the positive normal line and \(R_h\) the ramification
divisor on \(C\). Then, with either choice of generator,
\[
       \mathcal A\simeq N_C^+\otimes\OO_C(-R_h),\qquad
       \deg\mathcal A=2n .
\]
For each invariant K\"ahler form the given circle extends
symplectically to \(\SO(3)\) exactly when \(\deg\mathcal A=0\).
The following conditions are equivalent.
\begin{enumerate}[label=\textup{(\roman*)}]
\item The circle extends holomorphically to \(\SO(3)\).
\item \(\mathcal A\simeq\OO_C\), equivalently \(N_C^+\simeq\OO_C(R_h)\).
\item The relative scheme of lines is a trivial \(\PP^1\)-bundle over \(C\).
\item \(\operatorname{Aut}^0(X)\cong\mathrm{PGL}_2(\C)\).
\end{enumerate}
\end{cor}
\begin{proof}
In \eqref{generalmodel} the \(u,w\) directions along \(C\) are
\(\mathcal L,\mathcal L\otimes h^*T\), respectively, since the
homogeneous line there is \(\mathcal L^{-1}\) and the binary
divisor is smooth. The evaluation of the trace-free summand
\(h^*\OO(-d)\to\OO_C\) vanishes simply on \(R_h\), as seen in
the local equation \(c^2=f\). This proves the formula.
Apply Theorems~\ref{groups}, \ref{holomorphic} and \ref{autthm}.
For (iii) use Lemma~\ref{lines}. In a product the two disjoint
sections are graphs of maps \(C\to\PP^1\). Their intersection
number is the sum of the degrees, so both maps are constant.
The first section has normal line \(\mathcal A\), which is
therefore trivial. The converse is immediate.
\end{proof}
The symplectic extension need not preserve the specified
complex structure.
Holomorphic extension here imposes no invariance of a preassigned
form under the larger group.

\Needspace{9\baselineskip}
\begin{prop}[Components of the automorphism group]\label{components}
\statementbookmark{Proposition \thelem. Components of the automorphism group}
Take \(n\ge0\). Let \(\Gamma=\operatorname{Aut}(h,\mathcal A)\)
consist of automorphisms \(\gamma\) of \(C\) covering a projectivity
of the base and satisfying \(\gamma^*\mathcal A\simeq\mathcal A\).
Then
\[
 \pi_0\operatorname{Aut}(X)\simeq
 \begin{cases}
 \Gamma\times\Z/2,& n=0,\ \mathcal A\not\simeq\OO_C,\\
 \Gamma,&\text{otherwise}.
 \end{cases}
\]
\end{prop}
\begin{proof}
Write \(G=\operatorname{Aut}(X)\), \(N=N_G(S^1)\) and \(T_0\)
for the complexified circle. Every component meets \(N\), by
conjugacy of compact circles in \(G^0\). Thus it suffices to
compute \(N/(N\cap G^0)\).

By reconstruction the centralizer \(N^+\) restricts on \(C\)
to a subgroup of \(\Gamma\). To lift \(\gamma\in\Gamma\), observe
that it also preserves the class of \(\mathcal L\). Choose a lift
to \(\mathcal L\). Direct image and duality give a map of \(V\)
over the base projectivity inducing \(\gamma\) on the bisection.
Choose also a lift of the projectivity to \(T\). The transformed
quadratic form has the same divisor on \(\PP(V)\), so differs by
a nonzero constant. Rescaling the lift to \(T\) absorbs it and
gives the desired automorphism of \eqref{generalmodel}.

An element of the kernel fixes the base since \(h\) is onto.
On the attracting bundle \(V\) it acts linearly by equivariance,
preserving every direction of the bisection. On the tautological
line over the compact connected curve \(C\) it acts by a constant
scalar. The two directions in a general fiber span it, so the
action on \(V\) is scalar. By density the kernel is \(T_0\).

For \(n>0\) the unequal normal degrees of the ends prevent
reversal. For \(n=0\) interchanging \(u,w\) fixes \(C\) pointwise
and reverses the circle. Thus restriction to \(C\) together
with the sign on the circle identifies \(N/T_0\) with
\(\Gamma\times\{\pm1\}\) at \(n=0\), and with \(\Gamma\) otherwise.
In the affine case of Theorem~\ref{autthm}, \(N\cap G^0=T_0\)
because no nonzero translation normalizes the scalar circle.
In the \(\mathrm{PGL}_2\) case the additional Weyl coset is
represented in the completed-square model by
\[
                [u:v:w:r]\longmapsto[w:-v:u:r] .
\]
It induces the deck involution \(\iota\) on \(C\). Since \(\iota\)
is central in \(\Gamma\), the map
\((\gamma,s)\mapsto\gamma\iota^{(1-s)/2}\) has kernel
\(\langle(\iota,-1)\rangle\) and gives the claimed quotient.
\end{proof}

The group \(\Gamma\) is finite also for \(g=1\), since the base
projectivity preserves at least four branch points and there are
at most two lifts. For a nontrivial two-torsion point at \(n=0\)
the deck involution preserves \(\mathcal A\), but the connected
group is just \(T_0\). Thus the extra sign still survives.
The proposition makes no splitting assertion about \(G\).

\begin{cor}[The smooth Calabi--Yau example]\label{octic}
\statementbookmark{Corollary \thelem. The smooth Calabi–Yau example}
On \(M_{2,3}\) fix any symplectic form in class \(H+F\) admitting
an effective symplectic circle, and fix such a circle. The compatible
invariant complex structures up to biholomorphism form an
eight-dimensional family. The holomorphic
rotation locus has dimension five. For a fixed cover branched at
eight points it is the origin of the three-dimensional Jacobian
modulo cover automorphisms. All these threefolds are rational
with \(c_1=2Z\), distinct from the Calabi--Yau structure in \cite{Shen}.
\end{cor}

Indeed \(|n|<1\) forces \(n=0\). For each pair average a K\"ahler
form in this class over the circle, or over the rotation group at
the origin. Theorem~\ref{class} transports the complex structure to
the fixed symplectic circle manifold. Theorem~\ref{autthm} gives the dimensions.

\section*{Disclosure}
A generative AI tool (AI) assisted in developing and checking the
arguments, writing symbolic checks and preparing the manuscript.

\end{document}